\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=26mm]{geometry}
\usepackage{booktabs,array,longtable,enumitem,needspace,multicol}
\usepackage{tikz}
\usepackage{xcolor}
\definecolor{link}{RGB}{19,54,94}
\usepackage{hyperref}
\hypersetup{hidelinks,
  pdftitle={Potentially crystalline representations are potentially diagonalizable},
  pdfauthor={Luis Dieulefait and Nuno Freitas},
  pdfsubject={Local Galois representations and crystalline deformation rings},
  pdfkeywords={Potential diagonalizability, crystalline representations, crystalline deformation rings, Newton and Hodge polygons},
  bookmarksdepth=2}
\makeatletter
\newcommand{\compactcontents}{%
  \begingroup
  \setcounter{tocdepth}{1}%
  \setlength{\parskip}{0pt}%
  \hyphenpenalty=10000
  \small
  \renewcommand{\@pnumwidth}{2em}%
  \renewcommand{\@tocrmarg}{3em}%
  \section*{Contents}%
  \renewcommand{\l@section}{\@dottedtocline{1}{0em}{1.9em}}%
  \renewcommand{\l@part}[2]{\addpenalty{-\@highpenalty}%
    \addvspace{5pt}\begingroup\bfseries
    \@dottedtocline{0}{0em}{0em}{##1}{##2}\endgroup}%
  \begin{multicols}{2}\raggedcolumns
    \@starttoc{toc}%
  \end{multicols}
  \endgroup}
\makeatother
\setlist{nosep,leftmargin=*,topsep=3pt}
\setlist[enumerate,1]{label=\textup{(\arabic*)},ref=\textup{(\arabic*)}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\numberwithin{equation}{section}
\newcommand{\AAE}{\mathcal A_E}
\newcommand{\Ain}{A_{\mathrm{inf}}}
\newcommand{\bav}{\overline a}
\newcommand{\BB}{B_{\mathrm{cris}}}
\newcommand{\BC}{B_{\mathrm{cris}}^+}
\newcommand{\Bd}{B_{\mathrm{dR}}^+}
\newcommand{\BKring}{\mathfrak S}
\newcommand{\bt}{\mathfrak t}
\newcommand{\cB}{\mathcal B}
\newcommand{\Cbar}{\overline C}
\newcommand{\Cf}{{\Cp^\flat}}
\newcommand{\cO}{\mathcal O}
\newcommand{\Cp}{\mathbf C_p}
\newcommand{\cris}{\mathrm{cris}}
\newcommand{\ct}{\operatorname{Ct}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Dq}{\mathcal D}
\newcommand{\ed}{\mathrm e}
\newcommand{\eps}{\varepsilon}
\newcommand{\F}{\mathbf F}
\newcommand{\Fil}{\operatorname{Fil}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Ge}{\mathcal G_E}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\hj}{\mathbf h^{(j)}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Ks}{K_0}
\newcommand{\La}{\Lambda}
\newcommand{\Mat}{\operatorname{Mat}}
\newcommand{\Nbar}{\overline N}
\newcommand{\Of}{{\mathcal R^\flat}}
\newcommand{\OL}{\overline{\Q}_p}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Qp}{\mathbf Q_p}
\newcommand{\redp}{\mathrm{sp}}
\newcommand{\tgt}{\mathbf h}
\newcommand{\ttau}{\mathbf h_{\tau}}
\newcommand{\WE}{\mathcal W_E}
\newcommand{\wot}{\widehat\otimes}
\newcommand{\Z}{\mathbf Z}
\newcommand{\Zp}{\mathbf Z_p}

\begin{document}
\begin{center}
{\Large\bfseries Potentially crystalline representations\\
are potentially diagonalizable}\\[8pt]
{\large Luis Dieulefait$^{1}$,\quad Nuno Freitas$^{2}$}\\[6pt]
{\small
$^{1}$Departament de Matem\`atiques i Inform\`atica, Universitat de Barcelona, 08007 Barcelona, Spain\\
\hspace*{1em}and Centre de Recerca Matem\`atica (CRM), 08193 Bellaterra, Spain\\[1pt]
$^{2}$Instituto de Ciencias Matem\'aticas (ICMAT--CSIC), 28049 Madrid, Spain
}
\end{center}

\begin{abstract}
Let $K$ be a finite extension of $\Qp$. We prove that every
potentially crystalline representation of the absolute Galois group
of $K$ is potentially diagonalizable. That is, after restriction to
a finite extension it lies on the same irreducible component of a
crystalline lifting ring as a direct sum of characters. This answers
a question of Barnet-Lamb, Gee, Geraghty and Taylor. In their
automorphy lifting theorems the hypothesis of potential
diagonalizability can therefore be replaced by potential
crystallinity. There is no condition on the dimension, on $p$, on the
ramification of $K$ or on the Hodge--Tate weights, which may be
repeated. We also determine when two potentially crystalline
representations with the same labelled weights lie on a common
component after finite base change. This happens exactly when their
Newton polygons meet the Hodge polygon, averaged over the embeddings
of $K$, at the same integral ranks. Each class contains a sum of
inductions of characters of unramified extensions, and the same
statements hold with fixed determinant. The proofs build families of
crystalline period matrices from lattice chains in
characteristic~$p$.
\end{abstract}
\smallskip
{\small\noindent\textbf{2020 Mathematics Subject Classification.} Primary 11F80; Secondary 11F85, 14F30.\par
\par}

\compactcontents
\clearpage

\section{Introduction}\label{local:intro}
Let $p$ be a prime and let $K$ be a finite extension of $\Qp$ in
$\OL$. The automorphy lifting theorems of Barnet-Lamb, Gee, Geraghty
and Taylor \cite{BLGGT} allow the weight and the level at $p$ to
change. They apply to a global representation whose restrictions
to the decomposition groups above $p$ are \emph{potentially
diagonalizable}. This is a condition on a potentially crystalline
representation of $G_K=\Gal(\OL/K)$. After restriction to some finite
extension, it should lie on the same irreducible component of a
crystalline lifting ring as a direct sum of characters. The condition
was known in the ordinary and Fontaine--Laffaille cases and in a few
others, recalled below. In this paper we prove that it always holds.

We consider continuous representations of $G_K$ over finite
extensions of $\Qp$, and allow finite enlargement of the coefficient
field. Use the covariant $D_{\cris}$, so the Hodge--Tate weight of
the cyclotomic character is $-1$. Write the labelled weights in
nondecreasing order, with multiplicity,
\[
   \tgt_\sigma=(h_{\sigma,1},\ldots,h_{\sigma,n}),\qquad
   h_{\sigma,1}\le\cdots\le h_{\sigma,n},\qquad
   \sigma:K\hookrightarrow\OL .
\]
For a finite extension $L/\Qp$ write $L_0$ for its maximal
unramified subfield and $f_L=[L_0:\Qp]$ for its residue degree.

Say that two potentially crystalline representations of the
same labelled weights \emph{connect after base change} if over
some finite extension $L/K$ both are crystalline, reduce to the
trivial representation, and lie on the same geometric irreducible
component of the generic fibre of the framed crystalline lifting
ring for those weights pulled back to $L$. This definition allows
a further restriction to accommodate any choices of stable lattices
and bases. We recall the argument in \S\ref{local:rules}.

\begin{thm}\label{local:pd}
Let $p$ be any prime and $n\ge1$. Every potentially crystalline
$n$-dimensional representation of $G_K$ connects after base
change to a direct sum of crystalline characters of $G_L$ for
some finite extension $L/K$.
\end{thm}

This answers the question of Barnet-Lamb, Gee, Geraghty and
Taylor \cite[Introduction and \S1.4]{BLGGT}. To compare the definitions,
a connection on a crystalline lifting ring is a connection in their
sense. Conversely, their definition allows a potentially crystalline
component with crystallinity over a fixed finite extension. Restrict
to that extension and then far enough to trivialize the reductions.
Restriction carries the component into a crystalline component with
the pulled-back weights. Thus for connection to a sum of crystalline
characters, allowing finite base change gives exactly their notion
of potential diagonalizability. Independence of the choice of
stable lattice for this property is \cite[Lemma~1.4.1]{BLGGT}.

The automorphy lifting arguments of \cite{BLGGT} use the freedom to
pass to a field over which one can work on a component containing a
sum of characters. By Theorem~\ref{local:pd} this is possible for
every potentially crystalline representation. Hence in the theorems
of \cite[\S4]{BLGGT} the hypothesis of potential diagonalizability at
the places above the residual characteristic can be replaced by
potential crystallinity. Likewise a representation is potentially
diagonalizably automorphic in the sense of \cite[\S2.1]{BLGGT} as
soon as it is automorphic of level potentially prime to the residual
characteristic, since the associated local representations are then
potentially crystalline.

Earlier results include the ordinary and Fontaine--Laffaille
cases \cite[Lemma~1.4.3]{BLGGT}. Over unramified fields Gao and Liu
treat crystalline representations with weights in an interval of
length $p-1$ at each label \cite[Theorem~3.0.3]{GL}, and Bartlett
treats the range $[0,p]$ under a strong cyclotomic-freeness
hypothesis on the reduction \cite[Theorem~5.1.3]{Bar}.
For arbitrary $K$ and $p\ge5$, Bartlett, Le Hung and Levin prove
potential diagonalizability in dimension three with weights
$(0,1,2)$ at each label \cite[Theorem~1.1]{BLL}.
Theorem~\ref{local:pd} has no condition on the dimension, on $p$, on
the ramification of $K$ or on the weights, which may be repeated.

\subsection{Which sums of characters occur?}
Theorem~\ref{local:pd} does not say which sum of characters is
reached. Two sums of characters with the same labelled weights need
not connect to each other. The answer is governed by the position of
the Newton polygon relative to the Hodge polygon.

Let $H$ be the averaged Hodge polygon, linear between consecutive
ranks, with ordinates
\[
           H(d)=\bav_d=\frac{1}{[K:\Qp]}
                     \sum_{\sigma}\sum_{i=1}^{d}h_{\sigma,i}.
\]
For a potentially crystalline $V$, compute its Newton slopes
$\nu_1\le\cdots\le\nu_n$ over a field $L$ of crystallinity.
They are the valuations of the eigenvalues of $\varphi^{f_L}$
in any one unramified factor of $D_{\cris}(V|_{G_L})$,
divided by the absolute residue degree $f_L$, with $v_p(p)=1$.
Further restriction leaves both polygons unchanged.
The Newton polygon $N_V$ has ordinates $N_d(V)=\sum_{i\le d}\nu_i$.
Weak admissibility gives $N_V\ge H$, with equality at the
endpoints. Define the \emph{contact set}
\[
                   \ct(V)=\{0<d<n:N_d(V)=H(d)\}.
\]
Only integral ranks are counted.

\begin{thm}\label{local:main}
Two potentially crystalline representations with the same labelled
weights connect after base change if and only if their contact
sets agree.
\end{thm}

Here the Newton polygon can vary, and only its contacts with $H$
survive as invariants of the relation. Over a fixed field the
residual representation is additional data. There is a related
use of Hodge--Newton decomposition in the study of components of
affine Deligne--Lusztig varieties by Chen, Kisin and Viehmann
\cite[Theorem~1.1]{CKV}. In the setting of period domains, Gleason
and Louren\c{c}o prove geometric connectedness of the admissible
locus for fixed isocrystal and relative position
\cite[Theorem~1.1]{GLo}. Our comparison allows different
isocrystals and requires families of Galois representations.

\begin{cor}\label{local:count}
Fix the labelled weights. A subset $S\subset\{1,\ldots,n-1\}$
occurs as the contact set of a crystalline representation over
$K$ precisely when the following condition holds. For every
two consecutive elements $a<b$ of $S\cup\{0,n\}$ with $b-a>1$,
the slopes of $H$ on $[a,b]$ are not all equal.
If the averaged weights are strictly increasing there are
$2^{n-1}$ classes.

In each class the largest Newton polygon, in pointwise order,
is obtained by joining successive contacts and endpoints by
chords. Every rational convex polygon above $H$ with integral
break ranks, the same endpoints and the given contact set is
realized over $K$ in this class.
\end{cor}

One can choose a representative over the ground field using
only characters of unramified extensions. There is also a
fixed-determinant form of both theorems.

\begin{cor}\label{local:canonical}
Let $0=d_0<d_1<\cdots<d_r=n$ consist of the contacts and the
two endpoints. Put $b_i=d_i-d_{i-1}$ and let $K_b/K$ denote
the unramified extension of degree $b$. The class contains
a crystalline representation over $K$ of the form
\[
           \bigoplus_{i=1}^{r}\Ind_{G_{K_{b_i}}}^{G_K}\chi_i .
\]
Each summand is absolutely irreducible. Over the embeddings
extending $\sigma$, the crystalline character $\chi_i$ takes,
in cyclic order, the weights of ranks $d_{i-1}+1$ through
$d_i$ at $\sigma$. Its induction has constant Newton slope
equal to the slope of the corresponding chord.
\end{cor}

\begin{thm}[Fixed determinant]\label{local:detfix}
Theorem~\ref{local:pd} holds on the framed crystalline lifting
ring with the determinant of the given representation fixed.
If the two determinants agree after finite restriction,
Theorem~\ref{local:main} holds with this common determinant fixed.
More precisely, if the two points already have the same determinant
and lie on one geometric crystalline component with trivial
reduction over $L$, then they lie on one component with fixed
determinant over the unramified extension of $L$ of degree $p^{v_p(n)}$.
\end{thm}

For parallel weights $(0,1)$ the two classes are ordinary and
nonordinary. They have representatives with slopes $(0,1)$ and
$(1/2,1/2)$ respectively. For the distinction between ordinary
and nonordinary components in the Barsotti--Tate setting over
a fixed field for $p>2$, see Kisin \cite[Corollary~2.5.16]{Kis09}.

In rank four, suppose the ordered weights
at each label and the slopes are symmetric about their respective
means. Reflection in rank two preserves the contact set, so the
possibilities are
\[
              \varnothing,\qquad \{2\},\qquad
              \{1,3\},\qquad \{1,2,3\}.
\]
Figure~\ref{local:figure} shows the four chord polygons for
$(0,1,2,3)$. For $(0,1,1,2)$ the Hodge polygon is linear from
rank one to rank three. Two contacts at those ranks force the
contact at rank two as well.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=6.9mm,y=3.45mm,font=\small]
 \foreach \k/\cuts/\pts/\lab in {
  0/{(0,0)--(4,6)}/{}/\varnothing,
  1/{(0,0)--(2,1)--(4,6)}/{2}/\{2\},
  2/{(0,0)--(1,0)--(3,3)--(4,6)}/{1,3}/{\{1,3\}},
  3/{(0,0)--(1,0)--(2,1)--(3,3)--(4,6)}/{1,2,3}/{\{1,2,3\}}}{
   \begin{scope}[xshift=\k*35mm]
    \foreach \i in {1,2,3} \draw[black!14,line width=.35pt] (\i,-.4)--(\i,6);
    \draw[black!50,line width=1.15pt,line join=round]
           (0,0)--(1,0)--(2,1)--(3,3)--(4,6);
    \draw[link,line width=.92pt,line join=round] \cuts;
    \foreach \i in {1,2,3} {
      \draw[black!70,fill=white,line width=.5pt] (\i,{\i*(\i-1)/2}) circle (1.45pt);
    }
    \ifnum\k>0
     \foreach \i in \pts \fill[link] (\i,{\i*(\i-1)/2}) circle (1.95pt);
    \fi
    \node[anchor=north] at (2,-.91) {$\lab$};
   \end{scope}
 }
\end{tikzpicture}
\par\smallskip
\begin{minipage}{.93\linewidth}
\small\caption{The largest Newton polygon in each symmetric class
for weights $(0,1,2,3)$. The grey line is the Hodge polygon.
Filled circles indicate the internal contacts.}\label{local:figure}
\end{minipage}
\end{figure}

\subsection{Structure of the proof}
There are two distinct uses of a lattice. A lattice over the tilt
of $\mathbf C_p$ records enough of an integral Frobenius matrix
to deform it. A lattice over $B_{\mathrm{dR}}^+$ records the
filtration and controls which of these deformations give Galois
representations. We explain the passage between the two.

\begin{enumerate}
\item In \S\ref{local:oncomp} we detect a contact by reduction of
the characteristic polynomial of a normalized exterior power.
At a contact a subrepresentation takes the lowest weights at
every label. Splitting it by deformation reduces
Theorem~\ref{local:main} to the case of no contacts.
\item In \S\ref{local:criterion} we work with a matrix $P$ of
crystalline periods satisfying $\varphi(P)=PD$. Its de Rham
lattice need not be defined by an algebraic filtration along
a disc. A bounded splitting of the fundamental exact sequence
lets us lift principal parts. We use this to correct $P$ after an
arithmetic approximation of the lattice, keeping $D$ fixed. This gives a crystalline family on a
connected affinoid after one finite restriction.
\item In \S\ref{local:coef} we construct such matrices by
iterating Frobenius, starting at the given crystalline point
with its Breuil--Kisin module. In \S\ref{local:refine} we
reduce the construction of paths to a problem about lattices
in characteristic $p$. Triangular bases give a diagonal limit.
Exchanging two steps at a time arranges the labelled weights
at that limit, proving Theorem~\ref{local:pd}.
\item In \S\ref{local:contacts} the diagonal data form a product
of convex hulls of permutations. A single configuration of
lattices with two triangular limits realizes a transfer between
two coordinates. In the absence of contacts these transfers
connect every point to the barycentre.
\item In \S\ref{local:consequences} we construct the induced
representatives. An unramified twist of the universal representation
after restriction fixes the determinant on an entire component.
\end{enumerate}

\paragraph{Twists and labels.}
After a common restriction we can start with representations
crystalline over $K$. A common Tate twist preserves the questions
and lets us assume that all weights are strictly positive. Take
a coefficient field $E$ containing a normal closure of $K$.
For $\tau:E\to\Cp$ set
\[
 \ttau=(h_{\tau,1},\ldots,h_{\tau,n})
    :=\tgt_{\tau^{-1}|_K},\qquad
 a_{\tau,d}=\sum_{i\le d}h_{\tau,i},\qquad H_\tau=a_{\tau,n}.
\]
We use $\sigma$ for a label on $K$ and $\tau$ for a label on the
coefficient field. The latter indexes the factor of
$B_{\mathrm{dR}}^+\otimes_{\Qp} E$ evaluated by
$x\otimes y\mapsto x\tau(y)$. On enlarging $E$ repeat the
list at all extensions of $\tau$.

\section{What a contact detects}\label{local:oncomp}

\subsection{Families and changes of lattice}\label{local:rules}
We use the following elementary way of exhibiting a connection.
Let $R$ be a geometrically integral affinoid algebra over a
finite extension of $\Qp$. Suppose a continuous representation
$G_L\to\GL_n(R)$ has crystalline specializations at all
finite-extension points, with the same labelled weights.
Then any two of these specializations connect after base change.

Here is how to obtain the requisite map of lifting rings.
Use the spectral norm on $R$, which is a complete norm since
$R$ is reduced, and write $R^\circ$ for its unit ball. By continuity
we can pass to a finite extension $M/L$ so that
\[
           \rho(G_M)\subset 1+p^2\Mat_n(R^\circ).
\]
Enlarge the coefficient field to contain the images of every
embedding of $M$ and write $\cO$ for its ring of integers.
The inclusion persists under this extension of scalars.
The compact image is pro-$p$. Indeed, modulo each $p^m$ its
image is finite by compactness, and the successive congruence
quotients embed in additive groups killed by $p$.

The maximal pro-$p$ quotient of $G_M$ is topologically finitely
generated, since local class field theory gives finiteness of
$H^1(G_M,\F_p)$ and we may apply the pro-$p$ basis theorem.
For lifts $g_i$ of a generating set, let $x_1,\ldots,x_N$ be
the entries of the matrices $\rho(g_i)-1$. They are small enough
for the continuous substitution
\[
    \cO[[X_1,\ldots,X_N]]\longrightarrow R^\circ,\qquad
                    X_\nu\longmapsto x_\nu .
\]
Its image $A'$ is compact and closed. The induced bijection
from the quotient by the kernel is a homeomorphism by compactness.
Thus $A'$ is a complete Noetherian local $\cO$-algebra with its
maximal-ideal topology and the residue field of $\cO$. The
generator matrices reduce to the identity over $A'$, so their
inverses also belong to $\GL_n(A')$. Passing to limits gives a
continuous lift of the trivial representation to $A'$.

Universality now gives a map from the framed lifting ring
through $A'$ to $R$. After inverting $p$ it factors through
the crystalline quotient by \cite[Corollary~2.7.7]{Kis}, since
it does so at the finite-extension points and these are dense
in the reduced affinoid. In applying Kisin's convention we use
the dual representation, as his periods are equivariant
homomorphisms out of the representation. Geometric integrality
of $R$ puts the image in a single geometric component.

The crystalline generic fibre is formally smooth by
\cite[Theorem~3.3.8]{Kis}. Thus there is a unique component
through each point. Restriction preserves the component
relation by the maps of lifting rings, and any finite chain
of such families can be treated over a common extension.
To change a basis by $A\in\GL_n(E)$, conjugate along the matrix
$(1-z)I+zA$ on the closed unit disc with small open discs about
the zeros of its determinant removed. This is a geometrically
integral affinoid containing $0,1$, as recalled in
\S\ref{local:approx}. This proves independence of bases and
lattices after restriction. It also proves transitivity when
two adjacent families agree only up to isomorphism at a node.

Direct sum with a fixed crystalline representation preserves
connection, by the block sum map of framed lifting rings after
trivializing both reductions. The same holds for twisting by a
fixed crystalline character, and the inverse twist gives the
converse. If $0\to W\to V\to U\to0$ is crystalline, choose an
adapted basis and multiply its upper right block by $z$.
All the specializations on the closed unit disc are crystalline,
being isomorphic to $V$ for $z\ne0$ and to $W\oplus U$ for $z=0$.
Consequently
\begin{equation}\label{local:split}
                    V\ \text{connects after base change to}\ W\oplus U .
\end{equation}
These arguments also explain the relation with the operations
on components in \cite[\S1.4]{BLGGT}.

In fact all the connections constructed in
\S\S\ref{local:criterion}--\ref{local:contacts} are given by
finite chains of these families. The operations just described
can be performed on the families themselves.

\subsection{Subrepresentations of minimal Hodge sum}
For a filtered Frobenius module with coefficients we normalize
$t_H$ by averaging the sums of filtration jumps over the labels
and $t_N$ by summing the Newton slopes. These are the usual
invariants of the underlying module divided by $[E:\Qp]$.
Weak admissibility gives $t_N\ge t_H$ on every Frobenius
subobject with the induced filtration, with equality on the
whole module.

\begin{prop}\label{local:subrep}
Let $V$ be crystalline over $K$. A rank $0<d<n$ is a contact
if and only if, after enlarging coefficients, $V$ has a
$d$-dimensional subrepresentation taking the $d$ lowest weights
at each label. Such a subrepresentation takes the $d$ smallest
Newton slopes. It is unique if $\nu_d<\nu_{d+1}$.
The subrepresentations at all contacts can be chosen to form
a flag.
\end{prop}
\begin{proof}
In one unramified factor take a flag stable under
$\varphi^{f_K}$, ordering the eigenvalues by valuation, and
transport it by Frobenius to the other factors. This works
over a splitting field even in the presence of Jordan blocks.
If $D_d$ is the subobject of rank $d$, then
\begin{equation}\label{local:hnbound}
         N_d(V)=t_N(D_d)\ \ge\ t_H(D_d)\ \ge\ H(d).
\end{equation}
The second inequality holds at each label before averaging.
At equality both inequalities are equalities, so $D_d$ takes
the bottom $d$ weights at every embedding. Its subobjects
inherit the weak admissibility inequalities from the whole
module. Hence $D_d$ is weakly admissible and gives a crystalline
subrepresentation by \cite{CF}. At a strict gap its underlying
Frobenius subobject is the unique sum of the corresponding
generalized eigenspaces.

Conversely, the Newton sum of any such subrepresentation
equals its Hodge sum $H(d)$ and is at least $N_d(V)$.
Apply \eqref{local:hnbound} again.
\end{proof}

At a contact we have
$\nu_d\le H(d)-H(d-1)\le H(d+1)-H(d)\le\nu_{d+1}$.
In particular, strictly increasing averaged weights give
uniqueness at every contact.

\subsection{Constancy on components}\label{local:subsectioncontact}

\begin{lem}\label{local:bounded}
Let $A$ be a complete Noetherian local $\cO$-domain
of characteristic zero with finite residue field, where
$\cO$ is the ring of integers of a finite extension of
$\Qp$ and the structural map is local. Suppose
$b\in A[1/p]$ has absolute value at most one at every
finite-extension point. Then $A[b]$ is finite and local
over $A$. In particular the property that $b$ has
absolute value one is constant on these points.
\end{lem}
\begin{proof}
Choose a finite injection $S=\cO[[X_1,\ldots,X_r]]
\hookrightarrow A$ by completing a uniformizer of
$\cO$ to a system of parameters. Indeed completeness
and finiteness of the residue field give finiteness
over this power series ring, and equality of dimensions
gives injectivity. The monic minimal polynomial of $b$
over $\operatorname{Frac}S$ has coefficients in $S[1/p]$
by integrality and normality. At every algebraic point
of the open unit polydisc each root of the specialized
polynomial is a value of $b$ at a finite-extension
point. This follows by lying over for the finite
extension $S[1/p,b]\subset A[1/p]$, since the monic
polynomial presents $S[1/p,b]$ over $S[1/p]$.
Its coefficients are therefore bounded by one throughout
the open polydisc. Taking Gauss norms on closed polydiscs
of radii tending to one shows that they belong to $S$.
Thus $A[b]$ is a finite domain over the complete local
ring $A$, hence local. Every finite-extension point
extends to $A[b]$ with integral values. The maximal
ideal of the valuation ring contracts to the unique
maximal ideal of $A[b]$ by finiteness. Thus one value
of $b$ is a unit if and only if all are.
\end{proof}

\begin{prop}\label{local:invariant}
On every geometric component of a framed crystalline lifting
ring of fixed labelled weights the contact set is constant.
In particular connection after base change implies equality
of contact sets.
\end{prop}
\begin{proof}
Work over a field $L$ of crystallinity. After the common twist
of \S\ref{local:intro}, the weights lie in some interval $[0,h]$.
This translates both polygons by the same linear function and
preserves the contact set. Use $H$ and $N$ for the shifted polygons.
Enlarge the coefficient field to define the component, to contain
the images of all embeddings of $L$ and to contain scalars
$\alpha_d$ of valuation $f_L H(d)$. Let $A$ be the complete
local domain of the reduced closure of the component in the
integral lifting ring. Apply \cite[Theorem~2.5.5(2) and
Corollary~2.7.7]{Kis} to the dual of the universal representation.
We obtain a finite projective module over
$L_0\otimes_{\Qp} A[1/p]$ with semilinear Frobenius $\Phi$
specializing to the covariant crystalline modules.

In any one unramified factor form
\[
           F_d(X)=\det\bigl(XI-\alpha_d^{-1}
                     \textstyle\bigwedge^d\Phi^{f_L}\bigr)
                        \in A[1/p][X].
\]
The least valuation of a root at a finite-extension point is
$f_L(N_d-H(d))\ge0$. All coefficients are therefore bounded by
one. There is a contact at $d$ precisely when some root is a
unit, or equivalently when the reduction of $F_d$ is different
from $X^{\binom nd}$. By Lemma~\ref{local:bounded} the unit
condition on each coefficient is constant. This argument also
applies when several roots have the least valuation.
\end{proof}

\paragraph{Reduction to the case of no contacts.}
Suppose two representations have a common contact at $d$ and
their contact sets agree. After restricting to a common field
of crystallinity, split each at $d$ by
Proposition~\ref{local:subrep} and \eqref{local:split}.
The subrepresentations have the initial weight lists and
slopes, and the quotients have the final lists and slopes by
strictness of the filtered comparison. Thus their polygons are
the two corresponding pieces translated to the origin.
The contact sets agree separately on each side. Induction on
dimension and compatibility with direct sums reduce sufficiency
in Theorem~\ref{local:main} to the case of empty contact set.

\subsection{Realizing Newton polygons}\label{local:realize}
We give the existence assertion of Corollary~\ref{local:count}
directly over $K$. Take any polygon as there, with slopes
$\nu_1\le\cdots\le\nu_n$. Over sufficiently large $E$ choose
distinct elements $\lambda_i$ of valuations $f_K\nu_i$.
On a free module over $K_0\otimes_{\Qp}E$ let
semilinear Frobenius cycle the factors with identity transition
except for one transition $\diag(\lambda_i)$. A Frobenius
subobject with coefficients is then a coordinate subspace in
each factor with the same set of indices.

A single explicit flag puts all these subspaces in general
position. Choose distinct $c_1,\ldots,c_n\in E$ and let $U_r$
be the span of the first $r$ columns of the Vandermonde matrix
$(c_i^{\,j-1})_{i,j=1}^n$. At label $\sigma$ set
\[
     \Fil^q=U_{r_\sigma(q)},\qquad
     r_\sigma(q)=\#\{i:h_{\sigma,i}\ge q\}.
\]
Projection of $U_r$ onto any $n-d$ coordinates has rank
$\min(r,n-d)$ by the Vandermonde determinant. Thus its
intersection with a coordinate $d$-plane has dimension
$\max(0,r+d-n)$. This is precisely the filtration rule for
the $d$ lowest weights. Consequently $t_N\ge N_d\ge H(d)=t_H$
on every subobject with coefficients, with equality for the
whole module.

For completeness, these tests imply weak admissibility after
forgetting coefficients. Among all Frobenius subobjects choose
one of largest dimension maximizing $t_H-t_N$ in the usual
normalization. A maximum exists since the dimensions, filtration
jumps and eigenvalue multisets take only finitely many values.
For two subobjects the sum of the defects of their sum and
intersection is at least the sum of their defects. This follows
from additivity of $t_N$ and the inclusion of the sum of the
induced filtrations in the filtration of the sum. The maximizer
of largest dimension is therefore unique. Scalar multiplication
by $E^\times$ fixes it. It is a subobject with coefficients, so
the maximum is zero. Now \cite{CF} produces the desired
crystalline representation, with its $E$-action.

Between consecutive contacts convexity bounds the Newton polygon
above by the chord. The chord meets $H$ at an interior rank only
if $H$ is linear on the whole interval. Conversely the chords
through the prescribed ranks give a convex polygon, and this
observation determines all its contacts. This proves the
polygon assertions of Corollary~\ref{local:count}. The count
of classes follows from Theorem~\ref{local:main}.

\section{From period matrices to crystalline families}\label{local:criterion}

We first give a criterion involving only Frobenius and de Rham
lattices. Its main point is that arithmetic filtrations are
needed at just the two ends of a chain. A typical internal
junction has coefficients in a period ring and comes with no
Galois action.

Recall that the common twist has made all weights positive.
Write $m=n\max_{\tau}h_{\tau,n}$. In the product of
the rings $\Bd$ indexed by $\tau$ take
\[
  \Gamma=(\Gamma_\tau)_\tau,\qquad
  \Gamma_\tau=\diag(t^{h_{\tau,1}},\ldots,t^{h_{\tau,n}}).
\]
Use Fontaine's period rings for $\Cp$, with the usual
element $t$ defined from a generator of $\Zp(1)$. Put
\[
  \Ain=W(\cO_{\Cp^\flat}),\qquad u=[p^\flat],\qquad
  \xi=u-p,\qquad \mathcal J_j=\Bd/t^j\Bd\quad(j>0).
\]
Here $p^\flat$ comes from a compatible system of roots of $p$.
Write $\theta$ for reduction to $\Cp$ and $\varphi$ for
Witt vector Frobenius. Use the $p$-adic Banach topology
of $A_{\cris}[1/p]$ on $\BC$, and the natural quotient
Banach topologies on the $\mathcal J_j$. Frobenius acts on period
coefficients alone.

For a Banach $\Qp$-algebra $R$ use the notation
\[
  \cB_R=\BC\wot_{\Qp} R,\qquad
  \Dq_R=\varprojlim_j \mathcal J_j\wot_{\Qp} R.
\]
We use the completed projective tensor product. Write
$\cB_R[1/t]$ for the union with bounded powers of $t$
in the denominator. The maps $\BC\to\mathcal J_j$ are bounded, since the
divided powers of order at least $j$ vanish there and only
finitely many factorial denominators remain. Lemma~\ref{local:basis} justifies the natural inclusion
$\cB_R[1/t]\hookrightarrow\Dq_R[1/t]$. For $P\in\GL_n(\cB_R[1/t])$ write
\[
                   \La(P)=P^{-1}\Dq_R^n.
\]
An \emph{arithmetic} lattice of the prescribed type at a point
with coefficients in $E$ means a lattice of the form
$U^{-1}\Gamma^{-1}\Dq_E^n$ with
$U\in\GL_n(\OL\otimes_{\Qp} E)$. We use the canonical
embedding $\OL\hookrightarrow\Bd$.

\paragraph{Data on an interval.}
Use the closed unit disc $R_0=E\langle z\rangle$
with the two marked points $0,1$. Take
\begin{equation}\label{local:data}
 P\in\Mat_n(\cB_{R_0}),\qquad
 t^m P^{-1}\in\Mat_n(\cB_{R_0}),\qquad
 \varphi(P)=PD,\quad
 D\in\GL_n(F_{\mathrm{ur}}\otimes_{\Qp}R_0),
\end{equation}
where $F_{\mathrm{ur}}/\Qp$ is finite unramified. Require every $i$-rowed
minor in factor $\tau$ of $\Dq_{R_0}$ to be divisible
by $t^{a_{\tau,i}}$. Require elementary divisors
$(t^{h_{\tau,i}})_i$ at $0,1$ in each factor of
$\Bd\otimes E$. The factorization of $P$ away from a finite
set, proved in Lemma~\ref{local:gauss}, will let us work with
a lattice of this type over a whole affinoid.

A chain is a nonempty finite sequence of these intervals.
At a shared endpoint require
\begin{equation}\label{local:nodes}
          P_{\mathrm{next}}(0)=aP_{\mathrm{prev}}(1)b,
      \quad a\in\GL_n(E),\quad
      b\in\GL_n(F_{\mathrm{ur}}\otimes_{\Qp} E),
\end{equation}
allowing enlargement of $F_{\mathrm{ur}}$. Require arithmetic
lattices of the prescribed type at the two outside endpoints. When
$P_*$ denotes either outside matrix, set
\begin{equation}\label{local:act}
          r_*(g)=P_*\,g(P_*)^{-1}.
\end{equation}
This expression takes values in $\GL_n(E)$ on a
sufficiently small open subgroup, as proved below.

\begin{thm}\label{local:path}
For such a chain there is a finite extension $L/K$
over which the outside representations are crystalline
with the prescribed labelled weights and lie on the
same geometric irreducible component of a framed
crystalline deformation ring with these weights and
trivial reduction. One may pass to a further finite
extension to accommodate prescribed lattices and bases.
The connection is exhibited by a finite chain of
affinoid families as in \S\ref{local:rules}. In particular
a diagonal final matrix gives potential diagonalizability.
\end{thm}

The restriction on $D$ in \eqref{local:data} ensures that an
open subgroup fixes $D$. To obtain an action on the family it
remains to make the lattice $\La(P)$ stable under this subgroup.
The next two subsections perform this step.

\subsection{Positive periods, poles and norms}\label{local:positive}

All scalar extensions of Banach spaces in this proof
are over $\Qp$ unless indicated otherwise. We record details
to distinguish estimates at a finite order of $t$ from
estimates in a fixed Banach norm.

\begin{lem}\label{local:basis}
A strict short exact sequence of Banach spaces over $\Qp$
admits a bounded linear splitting. Completed tensoring with
a Banach space over $\Qp$ preserves the sequence and the
splitting. In particular
\begin{equation}\label{local:constants}
 (\cB_R[1/t])^{\varphi=1}\cap\Dq_R=R,
 \qquad
 \Dq_R/t^j\Dq_R=\mathcal J_j\wot R.
\end{equation}
For a fixed pole bound, extraction of the scalar in
the first identity is bounded in the norm on
$t^{-a}\cB_R$ transported from $\cB_R$.
\end{lem}
\begin{proof}
Replace the norm by an equivalent one taking nonzero
values in $p^\Z$. A basis of the unit ball modulo $p$,
lifted to the unit ball, gives a description as a space
of null families. A continuous surjection allows uniformly
bounded lifts of these basis vectors by the open mapping
theorem. This gives the splitting. Tensoring a Banach
space with the space of null families gives null families
in that Banach space, up to equivalent norms.

Apply the last observation using a basis of $R$.
All the claimed injections and the intersection assertion
can be tested coefficientwise. Use the fundamental exact
sequence, in the form
\begin{equation}\label{local:fund}
 0\longrightarrow\Qp t^a
 \longrightarrow(\BC)^{\varphi=p^a}
 \longrightarrow \mathcal J_a\longrightarrow0 \qquad(a\ge1)
\end{equation}
as recalled in \cite[\S1.1]{BS}. To see the surjectivity
directly, lift a class in $\mathcal J_a$ to $x\in\Ain[1/p]$,
using the definition of $\Bd$ by completion. By
\cite[Theorem~6.25(2)]{FO}, the map $p^{-a}\varphi-1$ on
$\Fil^a\BC$ is onto $\BC$ with kernel $\Qp t^a$. Hence we can
subtract from $x$ an element of $\Fil^a\BC$ with the same
image under $p^{-a}\varphi-1$. The difference is the required
eigenvector. The kernel in \eqref{local:fund} follows from the
same theorem. The eigenspace in \eqref{local:fund} is
closed, so this is a strict exact sequence of Banach spaces.
Thus a Frobenius-fixed element with denominator $t^a$ that is
integral in $\Bd$ has numerator in the indicated
one-dimensional kernel. For an element $x$ without poles,
apply the same argument to $tx/t$. Scalar extraction is bounded on this line. The same
coefficient description gives the second
identity in \eqref{local:constants}, using the split quotient
maps $\mathcal J_{i+j}\to \mathcal J_j$ with kernel $t^j \mathcal J_i$. In particular
$\Dq_R$ is complete for passage through these quotients
and an element invertible modulo $t$ is invertible.
\end{proof}

Changing $P$ to $FP$ with $\varphi(F)=F$ preserves the
Frobenius equation. We show that such changes realize
small perturbations of the right factor defining the lattice.

\begin{prop}[Linear correction of a lattice]\label{local:correct}
Over a Banach $E$-algebra $R$, suppose $P=L\Gamma U$ with $L,U\in\GL_n(\Dq_R)$
and $P,t^mP^{-1}$ over $\cB_R$ as in \eqref{local:data}.
If $U_a\in\GL_n(\Dq_R)$ is sufficiently close to $U$
modulo $t^m$ in the quotient Banach norm, there exists
\[
  F\in\GL_n(\cB_R[1/t])^{\varphi=1},\qquad
  \La(FP)=U_a^{-1}\Gamma^{-1}\Dq_R^n.
\]
\end{prop}
\begin{proof}
Write $\mathcal M=\Mat_n(\Dq_R)$ and use brackets for
principal parts modulo $\mathcal M$. For $V\in\GL_n(\Dq_R)$
we want to solve
\[
              [FPV^{-1}\Gamma^{-1}]=0
\]
with $F$ Frobenius fixed and close to $I$. If $FP$ is
integral, the obstruction belongs to the Banach space
\[
       W=(\mathcal M\Gamma^{-1})/\mathcal M
                  \ \subset\ t^{-m}\mathcal M/\mathcal M .
\]
Indeed, writing principal parts with denominator $t^m$,
we obtain $W$ by requiring the numerator in column $i$
of factor $\tau$ to be divisible by $t^{m-h_{\tau,i}}$
modulo $t^m$. These are closed conditions by
Lemma~\ref{local:basis}.

At $V=U$ the equation reduces to $[FL]=0$, since
$PU^{-1}\Gamma^{-1}=L$. We first
construct a bounded linear operator
\[
 S:W\longrightarrow\Mat_n(t^{-m}\cB_R)^{\varphi=1},
 \qquad [S(w)L]=w .
\]
For this, multiply $w$ on the right by $L^{-1}$, lift its
numerator modulo $t^m$ entrywise by a bounded splitting of
\eqref{local:fund} with $a=m$ tensored with $R$, and divide
by $t^m$. The identity $[S(w)L]=w$ implies that
$S(w)L\Gamma$ is integral by the definition of $W$. In
particular $S(w)P$ is integral for every $w$.

For general $V$ define an endomorphism of $W$ by
\[
            T_V(w)=[S(w)PV^{-1}\Gamma^{-1}],
            \qquad T_U=\mathrm{id}_W .
\]
It depends continuously in operator norm on $V\bmod t^m$.
Indeed, to recover $S(w)P\bmod t^m$, compute $t^mS(w)P$
modulo $t^{2m}$ and divide by $t^m$ on the kernel of reduction
modulo $t^m$. This is bounded by Lemma~\ref{local:basis}.
The remaining operations use only $V^{-1}\bmod t^m$.
For $V=U_a$ sufficiently close to $U$, the Neumann series
gives a uniformly bounded inverse of $T_V$. Take
\[
          F=I-S\big(T_V^{-1}([PV^{-1}\Gamma^{-1}])\big).
\]
This solves the equation. Moreover $F$ tends to $I$ in the
norm of $t^{-m}\cB_R$, since the principal part in parentheses
vanishes at $V=U$.

The matrix $FPV^{-1}\Gamma^{-1}$ is integral. As
$\det(PV^{-1}\Gamma^{-1})$ is a unit of $\Dq_R$, we have
$\det F\in\Dq_R$. It is Frobenius fixed, hence belongs
to $R$ by \eqref{local:constants}, and tends to one there
by bounded scalar extraction with denominator $t^{nm}$.
Thus $\det F$ is a unit of $R$ for $V$ close enough to $U$.
Consequently $F$ is invertible over $\cB_R[1/t]$ by its
adjugate, and $FPV^{-1}\Gamma^{-1}$ is invertible over
$\Dq_R$. This proves the claimed equality of lattices.
\end{proof}

\begin{rem}
At a finite-extension point this has a geometric interpretation.
For the isocrystal with Frobenius $D\varphi$, the map $x\mapsto Px$
intertwines $D\varphi$ and $\varphi$ over $\BB$. Taking
Frobenius invariants identifies the modules over
$B_e=\BB^{\varphi=1}$, with the point's coefficients understood.
At infinity $P$ takes $\La(P)$ to the standard de Rham lattice.
These are the two parts of a trivialization of the modified bundle
on the Fargues--Fontaine curve. Proposition~\ref{local:correct} constructs
a trivialization $FP$ for nearby choices of the right factor $U$,
with control of $F-I$ in a fixed Banach norm.
\end{rem}

\subsection{Arithmetic approximation of lattices}\label{local:approx}

Proposition~\ref{local:correct} reduces the approximation of
a filtration to an approximation in a single Banach space.

\begin{lem}\label{local:dense}
For every $j>0$ and every Banach $\Qp$-space $R$ the image of
$\OL\otimes_{\Qp} R$ is dense in $\mathcal J_j\wot_{\Qp}R$.
\end{lem}
\begin{proof}
Colmez's density theorem \cite[Th\'eor\`eme~1(iii)]{Col}
identifies $\Bd$ with the completion of $\OL$ for
its induced topology. The topology here is the inverse
limit of the Banach topologies of the finite quotients.
In particular $\OL$ is dense in each $\mathcal J_j$, by continuity
and surjectivity of the quotient map. Approximate the
first factor in each term of a finite tensor, then use
density of finite tensors in the completed product.
\end{proof}

This uses the topology induced from $\Bd$ on algebraic
numbers. No assertion about continuity of the embedding
for the ordinary absolute value on $\OL$ is needed.

To exclude finitely many points of the closed unit disc
over $\Cp$ distinct from $0,1$, remove small open discs about
algebraic approximations to them. Take radii in $|\OL^\times|$
and remove all conjugates as well. The distances of the centres
to $0,1$ are unchanged by conjugation. Thus one may keep both
endpoints. After a finite coefficient extension the complement
is a rational domain given by the inequalities $|z-c|\ge r_c$
for all these discs, with the same exclusions in every
coefficient embedding. We denote its affinoid algebra by $R$,
enlarging $E$ and repeating its lists as necessary.

This domain is geometrically integral. Indeed, over $\Cp$ each
classical point $x$ is joined to the Gauss point by the path
of disc seminorms with centre $x$ and radius $s$ increasing
from zero to one. The norm of $z-c$ along this path is
$\max(|x-c|,s)\ge r_c$. Thus the affinoid is connected, since
a nontrivial idempotent would separate two classical points,
and it is smooth as a subdomain of the line.

\begin{lem}\label{local:gauss}
For each interval one may choose such a domain over which
\[
             P=L\Gamma U,\qquad L,U\in\GL_n(\Dq_R).
\]
At either endpoint $e$ one may prescribe any right
factor $U_e\in\GL_n(\Dq_E)$ satisfying
$\La(P(e))=U_e^{-1}\Gamma^{-1}\Dq_E^n$.
\end{lem}
\begin{proof}
We first choose pivots simultaneously at all endpoints and in
all factors. For $A,C\in\GL_n(\Qp)$ consider the leading
$i$-rowed minor of $APC$ in factor $\tau$ at an endpoint.
Put $s_i=a_{\tau,i}$. By Cauchy--Binet and the bounds on the minors of $P$,
this minor is divisible by $t^{s_i}$. After division its
reduction modulo $t$ is a polynomial in the entries of $A,C$
over $\Cp$.
This polynomial is nonzero. Indeed, the elementary divisors
give some minor of order exactly $s_i$, and permutation
matrices bring it to the leading position. There are finitely
many such polynomials, so by Zariski density of
$\GL_n(\Qp)^2$ in $\GL_n(\Cp)^2$ we may choose one pair
$A,C$ for which they are all nonzero.

Use the idempotents of $\OL\otimes E$ and work factor by
factor. Each normalized leading minor of $APC$ reduces to an
analytic function on the closed disc over $\Cp$, nonzero at
both endpoints. Remove its finitely many zeros as above.
The normalized minors now reduce to units, so are units in
$\Dq_R$ in the corresponding factors. Gaussian elimination
gives $APC=L'\Gamma U'$. Indeed the first pivot is
$t^{h_{\tau,1}}$ times a unit and divides every entry.
The $i$-rowed minors of the Schur complement are bordered
minors of size $i+1$ divided by this pivot. The divisibility
bounds and the unit conditions on the normalized leading
minors therefore hold for the remaining list of weights,
giving the factorization by induction. Taking $L=A^{-1}L'$
and $U=U'C^{-1}$ factors the original $P$, so the Frobenius
matrix $D$ and the node relations \eqref{local:nodes}
are unchanged.

For endpoint changes write $B_e=U_eU(e)^{-1}$.
Equality of the two lattices means that $B_e$ stabilizes
$\Gamma^{-1}\Dq_E^n$, or equivalently that
$\Gamma B_e\Gamma^{-1}\in\GL_n(\Dq_E)$. Interpolate
$B(z)=(1-z)B_0+z B_1$. Both $B$ and
$\Gamma B\Gamma^{-1}$ are integral. Their common
determinant reduces to a polynomial nonzero at both
endpoints. Remove its finitely many zeros in the same way.
Replace $U$ by $BU$ and $L$ by
$L\Gamma B^{-1}\Gamma^{-1}$.
\end{proof}

\begin{prop}\label{local:arith}
There are modified period matrices $\widetilde P=FP$
on these domains, with $F$ as in Proposition~\ref{local:correct},
such that
\begin{equation}\label{local:arith-form}
   \La(\widetilde P)=U_a^{-1}\Gamma^{-1}\Dq_R^n,\qquad
   U_a\in\Mat_n(L_1\otimes_{\Qp} R)\cap\GL_n(\Dq_R)
\end{equation}
for a single finite extension $L_1/\Qp$. The two
outside lattices are unchanged, and at shared endpoints
\[
           \La(\widetilde P_{\mathrm{next}}(0))
             =b^{-1}\La(\widetilde P_{\mathrm{prev}}(1)).
\]
\end{prop}
\begin{proof}
Choose outside right factors in $\GL_n(\OL\otimes E)$
giving the prescribed lattices, and at each internal
node choose one right factor $U_*$ on the preceding
interval. Prescribe $U_* b$ on the next one.
These prescriptions are allowed by \eqref{local:nodes} and
Lemma~\ref{local:gauss}. This choice before approximation is important. A
nonzero algebraic constant always has $t$-order zero, so
independent approximations need not give the same lattice
at a node.

Approximate $U$ modulo $t^m$ as closely as desired
in $\mathcal J_m\wot R$ by matrices over $\OL\otimes R$,
using Lemma~\ref{local:dense} and density of algebraic tensors.
Approximate each $U_*$ once over $\OL\otimes E$ and
use that approximation times $b$ on the other side.
Retain the given algebraic outside values exactly.
Adjust the approximations by linear interpolation of
the endpoint errors. These errors are small since
evaluation is bounded. We obtain $U_a$ arbitrarily
close at order $m$ and invertible modulo $t$, hence
invertible in $\Dq_R$. All coefficients on the period
side lie in a common finite extension $L_1$. Enlarge it to contain $K$, $F_{\mathrm{ur}}$ and all
conjugates of $E$. Thus $G_{L_1}$ fixes the
idempotents of $\OL\otimes E$.

Apply Proposition~\ref{local:correct}. This gives
\eqref{local:arith-form}, and the prescribed values of $U_a$
give the endpoint assertions.
\end{proof}

\subsection{Galois representations and components}\label{local:descend}

\begin{proof}[Proof of Theorem~\ref{local:path}]
Use the common field $L_1$ from Proposition~\ref{local:arith}.
For $g\in G_{L_1}$ put
\[
            r(g)=\widetilde P\,g(\widetilde P)^{-1}.
\]
This is Frobenius fixed since $\varphi(\widetilde P)
=\widetilde P D$ and $g(D)=D$. Its entries and those
of its inverse belong to $\Dq_R$ because
$\La(\widetilde P)$ is stable under $g$ by
\eqref{local:arith-form}. Indeed $g$ acts trivially on
$R$ and $g(t)/t$ is a unit. Thus $r(g)\in\GL_n(R)$
by \eqref{local:constants}, and the cocycle identity is the
homomorphism identity.

The action on $\BC$ is continuous on each vector for
the $p$-adic Banach topology and uniformly bounded.
To see this first on $\Ain$, the action there is
continuous for the weak topology, and $u^a\to0$
$p$-adically in $A_{\cris}$, by $u=p+\xi$ and
$\xi^j\in j! A_{\cris}$. Then use the divided powers,
density and stability of $A_{\cris}$. The same
continuity holds on $\cB_R$ and with a fixed denominator
$t^a$. Both $\widetilde P$ and its inverse have
fixed such bounds. Consequently $r$ is continuous
by the last assertion of Lemma~\ref{local:basis}.

At every finite-extension point of $R$ this is a
crystalline representation. The columns of the
specialized $\widetilde P$ are invariant vectors in
the tensor product with $\BB$ and form a basis over
that period ring with coefficients. Taking invariants
gives the comparison isomorphism since
$\BB^{G_{L_1}}$ is the maximal unramified subfield
of $L_1$. In the de Rham comparison the filtration
is given by the lattice \eqref{local:arith-form}. More
explicitly, a vector of the de Rham module is in
$\Fil^j$ exactly when its coordinates after application
of $U_a$ in factor $\tau$ in entries $i$ with
$h_{\tau,i}<j$ are zero.
Indeed the filtration tests membership in $t^j\La(\widetilde P)$,
and a nonzero algebraic coordinate has $t$-order zero.
Here the specialized $U_a$ is invertible over the
tensor product of $L_1$ and the coefficient field
of the point, since it is invertible after extension
to $\Cp$. For any embedding $\sigma':L_1\hookrightarrow\OL$,
the factor used to read its weights is obtained by
extending $(\sigma')^{-1}$ to an automorphism of
$\OL$ and restricting to $E$. This proves the claimed labelled weights.
The same reasoning applies to \eqref{local:act}.

At a node, $D_{\mathrm{next}}=b^{-1}D_{\mathrm{prev}}\varphi(b)$
on specializing. Hence
\[
       \widetilde P_{\mathrm{next}}(0)
       \big(\widetilde P_{\mathrm{prev}}(1)b\big)^{-1}
                  \in\GL_n(E)
\]
by Frobenius invariance, equality of lattices and
\eqref{local:constants}. This identifies the representations
up to a constant change of basis. The same calculation
without $b$ compares the two outside representations
with \eqref{local:act}.

We have obtained continuous crystalline families on the
geometrically integral domains, with the outside points and
the identifications at nodes as prescribed. Apply
\S\ref{local:rules}. If the last matrix is diagonal, its
outside representation is a direct sum of characters.
\end{proof}

\section{Integral Frobenius matrices}\label{local:coef}
We construct the periods of \S\ref{local:criterion} in two steps.
First we lift a solution of a Frobenius equation modulo the
coefficient uniformizer. Then we compare the integral Frobenius
matrix with its specialization at the residue field of the tilt.
The same convergence estimate will control changes of basis and
recover the Galois action at the original crystalline point.

\subsection{Coefficient rings}

Keep the conventions of \S\ref{local:criterion}. Put
\[
  \Cf=\Cp^\flat,\quad \Of=\cO_{\Cf},\quad
  \Ain=W(\Of),\quad u=[p^\flat],\quad\xi=u-p,
  \qquad v(p^\flat)=1.
\]
Let $E/\Qp$ be finite with integers $\cO$, uniformizer
$\pi$, ramification index $e$ and residue degree $f$.
Fix the unramified subfield $E_0$. Use the rings
\[
   \AAE=\Ain\otimes_{\Zp}\cO,\qquad
   \WE=W(\Cf)\otimes_{\Zp}\cO,\qquad
   \AAE/\pi=\prod_{j\bmod f}\Of .
\]
Here and throughout, the Frobenius $\varphi$ acts on
the Witt vectors alone. The decomposition lifting that
modulo $\pi$ is
\[
      \AAE=\prod_j A_j,\qquad
      A_j=\Ain\otimes_{\cO_{E_0},j}\cO,
\]
where $j$ denotes an embedding of the unramified subring
into $W(\overline{\F}_p)$. Index so that $\varphi$
sends factor $j-1$ to factor $j$. Each $A_j$ is local,
$\pi$-adically complete, with reduction $\Of$. It embeds
in the corresponding complete discrete valuation ring
factor of $\WE$ by the Eisenstein description. Thus
$\AAE$ is $\pi$-saturated in $\WE$, as also follows
on reducing the inclusion modulo $\pi$. The notation
$\langle z\rangle$ on the integral rings means restricted
series for the $\pi$-adic topology, with $\varphi z=z$.

We need $\varphi^r(a)-\varphi^r(a_0)$ to tend to zero
rapidly and uniformly in $z$, with $a_0$ the specialization
of $a$ at the residue field of the tilt. We use the
subring $\Ge(z)$ of $\AAE\langle z\rangle$
consisting of elements
\begin{equation}\label{local:controlled}
        a=a_0+[d]a_+,\qquad
        a_0\in(W(k)\otimes_{\Zp}\cO)\langle z\rangle,
        \quad a_+\in\AAE\langle z\rangle,\quad
        d\in\Of,\quad 0<v(d)<\infty,
\end{equation}
where $k$ is some finite extension of $\F_p$ and may
increase. Put $\Ge=\Ge(z)\cap\AAE$.
Projection $\Of\to\overline{\F}_p$ gives $a\mapsto a_0$,
denoted $\redp$. This is independent of all choices.
For finitely many expressions we may use the same
$k$ and $d$. Take $k$ to contain the residue field
of $E$. Each idempotent belongs to $\Ge$.

\begin{lem}\label{local:good}
These rings are closed under taking inverses of elements
invertible in the ambient rings and are $\pi$-saturated
there. They surject onto the respective reductions
modulo $\pi$. In each factor the constant ring
${\Ge}_j$ surjects onto $\cO_{\Cp}$ by every extension
$\theta_\tau$ of $\theta$ given by an embedding
$\tau:E\to\Cp$ above $j$.
\end{lem}
\begin{proof}
For inverse closure let $a$ be a unit in the ambient ring.
Its specialization $a_0$ is invertible already over the finite
coefficient ring of \eqref{local:controlled}. Indeed, modulo $\pi$
this is the unit test for polynomials over a product of fields,
which is unchanged on extending the fields. Lift the inverse by
completeness. Now $a^{-1}-a_0^{-1}=-[d]a^{-1}a_+a_0^{-1}$.
For saturation, if $a$ is divisible by $\pi$, so is its
specialization $a_0$ over the finite coefficient ring. Since $[d]$
is a non-zero-divisor modulo $\pi$, the congruence
$[d]a_+\equiv0\bmod\pi$ forces $a_+$ to be divisible by $\pi$
in the ambient ring. Dividing the expression by $\pi$ gives the claim.

In a factor, lift an element of $\Of$ by first lifting its residue
in $\overline{\F}_p$ and then taking the Teichm\"uller lift of
the difference, which has positive valuation unless zero.
Lift polynomials coefficientwise. For $\cO_{\Cp}$ use the same
construction, choosing compatible $p$-power roots of the
difference. Subtracting residues before taking Teichm\"uller lifts
ensures the divisibility required by \eqref{local:controlled}.
\end{proof}

\subsection{Trivializations}\label{local:triv}

Write $G_j$ and $G_j(z)$ for the factors at $j$
of $\Ge$ and $\Ge(z)$, respectively. Frobenius preserves $\Ge(z)$
and cyclically permutes the factors.

Let $C\in\Mat_n(\Ge(z))$ and suppose
\begin{equation}\label{local:detC}
                 \det C\cdot c=(-\xi)^m,\qquad c\in\Ge(z).
\end{equation}
Put $D=\redp(C)$. The determinant of $D$ divides $p^m$
integrally, so $D$ is invertible over
$F_{\mathrm{ur}}\otimes_{\Qp} E\langle z\rangle$, with $F_{\mathrm{ur}}=W(k)[1/p]$
for some finite $k$ as above. A trivialization of the
reduction is a matrix
\begin{equation}\label{local:modpi}
   \Nbar\in\Mat_n\left(\prod_j\Of[z]\right),\qquad
   \varphi(\Nbar)=\Nbar\Cbar,\qquad
   \det\Nbar_j\in\Cf^\times .
\end{equation}
The determinant condition in \eqref{local:modpi} means a nonzero constant
in the polynomial ring over $\Cf$. It need not be
a unit in $\Of$.

\begin{lem}\label{local:lift}
Given \eqref{local:modpi} with $C$ integral, there is a lift
\[
 N\in\Mat_n(\AAE\langle z\rangle),\qquad
  \varphi(N)=NC,\qquad N\in\GL_n(\WE\langle z\rangle).
\]
In fact, every solution in $\GL_n(\WE\langle z\rangle)$
has entries in $\AAE\langle z\rangle$, and any two differ by
left multiplication by an element of $\GL_n(\cO\langle z\rangle)$.
These statements also hold without the parameter and require
only $C\in\Mat_n(\AAE\langle z\rangle)$.
\end{lem}
\begin{proof}
The key observation is that every solution over $\prod_j\Cf[z]$
of
\[
  \varphi(X)-X\Cbar=B,\qquad
  B\in\Mat_n\left(\prod_j\Of[z]\right)
\]
is integral. If the minimum valuation of the coefficients of $X$
over all factors were $s<0$, that of $\varphi(X)$ would be $ps<s$,
whereas $X\Cbar+B$ has minimum at least $s$.

Given $\Nbar$, the equation is also solvable for every $B$.
Substitute $X=Y\Nbar$. Since $\Nbar$ is invertible over
$\prod_j\Cf[z]$, it suffices to solve
\[
             \varphi(Y)-Y=B\varphi(\Nbar)^{-1}.
\]
Solve for each coefficient separately. Going around the cycle
of $f$ factors gives an equation $x^{p^f}-x=b$ over the
algebraically closed $\Cf$. The observation above gives
integrality of $X$. This is precisely the correction needed to
lift a solution from modulo $\pi^\ell$ to modulo $\pi^{\ell+1}$,
taking $B$ to be the negative of the error divided by $\pi^\ell$
and reduced modulo $\pi$. Iteration gives $N$. Its reduction is
invertible over $\prod_j\Cf[z]$, so completeness gives
invertibility over $\WE\langle z\rangle$.

For two solutions $N_1,N_2$ invertible over $\WE\langle z\rangle$,
the ratio $N_1N_2^{-1}$ is Frobenius fixed. In a $\Zp$-basis
of $\cO$ one sees that $\WE^{\varphi=1}=\cO$, so the ratio and
its inverse have entries in $\cO\langle z\rangle$.
Finally, any such solution reduces to a matrix satisfying
\eqref{local:modpi}, by the initial observation with $B=0$.
Compare it with the integral lift just constructed to obtain
the asserted integrality.
\end{proof}

\subsection{Normalized Frobenius iterates}

Put $R_0=E\langle z\rangle$. Use the rings $\cB_{R_0}$ and
$\Dq_{R_0}$ of \S\ref{local:criterion}, to which
$\AAE\langle z\rangle$ maps naturally. For a matrix $A$ put
$A_{[r]}=A\varphi(A)\cdots\varphi^{r-1}(A)$.

\begin{prop}\label{local:period}
Given \eqref{local:detC} and \eqref{local:modpi}, take $N$
as in Lemma~\ref{local:lift}. The limit
\begin{equation}\label{local:Q}
          P=\lim_{r\to\infty}\varphi^r(N)D_{[r]}^{-1}
           =\lim_{r\to\infty}NC_{[r]}D_{[r]}^{-1}
\end{equation}
exists over $\cB_{R_0}$, satisfies \eqref{local:data}, and
is equivalent to $C$ by invertible left and right changes
over $\Dq_{R_0}$.
\end{prop}
\begin{proof}
For $d$ as in \eqref{local:controlled} we have
$\varphi^r([d])\in u^{\lfloor p^rv(d)\rfloor}\Ain$.
The $p$-divisibility of $u^\ell$ in $A_{\cris}$ grows at
least linearly in $\ell$, since in the expansion of
$(p+\xi)^\ell$ the term with $\xi^i$ has divisibility
at least $\ell-i+\lfloor i/p\rfloor$. Thus the divisibility
of $\varphi^r(C-D)$ grows at least as $\delta p^r-O(1)$ for
some $\delta>0$, uniformly in the parameter. Each inverse
$\varphi^i(D)^{-1}$ costs at most $m$ powers of $p$.

Consider first $Q_r=C_{[r]}D_{[r]}^{-1}$. The difference
\[
          Q_{r+1}-Q_r=C_{[r]}\varphi^r(C-D)D_{[r+1]}^{-1}
\]
tends to zero by the estimate. Thus $Q_r$ converges to a matrix
$Q$ over $\cB_{R_0}$, and $P=NQ$ gives \eqref{local:Q}.
Passing to the limit in $Q_{r+1}=C\varphi(Q_r)D^{-1}$ gives
\begin{equation}\label{local:eqQ}
                   P=NC\varphi(Q)D^{-1}.
\end{equation}
Since $\varphi(N)=NC$, this also proves $\varphi(P)=PD$.

We compute the determinant by comparison with one scalar period.
Take $\bt\in\Ain$ with nonzero reduction and
$\varphi(\bt)=-\xi\bt$. This is Lemma~\ref{local:lift} in rank
one for $E=\Qp$, starting with a $(p-1)$-st root of $-p^\flat$.
The convergence just proved gives
\[
      t_*=\lim_{r\to\infty}p^{-r}\varphi^r(\bt)
           =\bt\prod_{i\ge0}\left(1-\frac{\varphi^i(u)}p\right).
\]
Every factor is nonzero in the domain $\BC$ and the tail is a
unit, so $t_*\ne0$. Its image under $\theta$ is zero and
$\varphi(t_*)=p t_*$. By \eqref{local:fund} it lies in
$\Qp^\times t$.

The complementary factor $c$ in \eqref{local:detC} comes with
its own trivialization. Indeed, put
\[
    y=\bt^m(\det N)^{-1}\in\WE\langle z\rangle^\times,\qquad
    c_0=\redp(c).
\]
The two Frobenius equations give $\varphi(y)=yc$. By
Lemma~\ref{local:lift}, $y$ belongs to $\AAE\langle z\rangle$.
Since $\det D\cdot c_0=p^m$, the same convergence argument
applies to $P_c=\lim_r\varphi^r(y)(c_0)_{[r]}^{-1}$.
Indeed the product of the determinant of the $r$-th term
in \eqref{local:Q} with the $r$-th term for $P_c$ is
$(p^{-r}\varphi^r(\bt))^m$. Taking limits gives
\[
       \det P\cdot P_c=t_*^m,\qquad
       t^m P^{-1}=(t/t_*)^m P_c\operatorname{adj}(P)
                    \in\Mat_n(\cB_{R_0}).
\]
This proves the required pole bound even if $P_c$ vanishes
modulo $t$.

Finally, the scalar analogue of \eqref{local:eqQ} gives
$P_c=yc\varphi(Q_c)c_0^{-1}$ with $Q_c=\lim_r c_{[r]}(c_0)_{[r]}^{-1}$.
Multiplying this identity by the determinant of \eqref{local:eqQ}
gives
\[
 t_*^m=(-\xi)^m\bigl(y\det N\bigr)
        \bigl(\varphi(Q_c)c_0^{-1}\det(\varphi(Q)D^{-1})\bigr).
\]
In $\Dq_{R_0}$ both $t_*$ and $\xi$ generate the ideal of the
non-zero-divisor $t$. Cancelling $t^m$ shows that all factors
outside $(-\xi)^m$ on the right are units. In particular both
outside matrices in \eqref{local:eqQ} are invertible, proving
the equivalence with $C$.
\end{proof}

\begin{lem}\label{local:gauge}
For $B\in\GL_n(\Ge(z))$ and $B_0=\redp(B)$ the change
$C\mapsto B^{-1}C\varphi(B)$, $N\mapsto NB$ gives
$P\mapsto PB_0$. Changing the trivialization at an endpoint
contributes only a left factor in $\GL_n(\cO)$.
\end{lem}
\begin{proof}
The new $r$-th term is
\[
            \varphi^r(N)\varphi^r(BB_0^{-1})D_{[r]}^{-1}B_0.
\]
Replacing $\varphi^r(BB_0^{-1})$ by $I$ changes the limit
by zero by the estimate in Proposition~\ref{local:period}.
The last assertion is Lemma~\ref{local:lift}.
\end{proof}

\subsection{The crystalline endpoint}\label{local:initial}

For $\tau$ above $j$ choose compatible roots defining
$y_\tau=\tau(\pi)^\flat\in\Of$ and write
\[
           \xi_\tau=[y_\tau]-\pi\in G_j,\qquad
                    v(y_\tau)=1/e .
\]
For $x$ a scalar write $D_r(x)=\diag(x I_r,I_{n-r})$.

\begin{lem}\label{local:primitive}
The map $\theta_\tau:A_j\to\cO_{\Cp}$ has kernel
$(\xi_\tau)$. In $G_j$ one has
\[
                 \xi=c\prod_{\tau\mid j}\xi_\tau,
                 \qquad c\in G_j^\times .
\]
Whenever $X\in A_j$ and $\xi_\tau X\in G_j$ one
has $X\in G_j$. At embedding $\tau$ the factor
$\xi_\tau$ has $t$-order one and all the other
factors have order zero.
\end{lem}
\begin{proof}
Modulo $\pi$ the surjection is
$\Of\to\cO_{\Cp}/\tau(\pi)$ with kernel the elements
of valuation at least $1/e$. This follows from
$x\mapsto x^\sharp\bmod p$ and the equality of
valuations. Thus successive subtraction of multiples
of $\xi_\tau$ and division by $\pi$ gives the kernel
claim by completeness. The factors for different
embeddings are distinct primes, since evaluation of
$\xi_\tau$ at $\tau'$ is $\tau(\pi)-\tau'(\pi)$.
Their product divides $\xi$, and the quotient is
a unit by comparing valuations modulo $\pi$. For the division
assertion, observe that $[y_\tau]X$ always belongs to $G_j$
by \eqref{local:controlled}. Thus $\pi X=[y_\tau]X-\xi_\tau X$
belongs to $G_j$ under the stated hypothesis, and we use
$\pi$-saturation in Lemma~\ref{local:good}. Thus the unit is in $G_j$
with its inverse. The assertions on orders follow
from the product formula.
\end{proof}

\begin{prop}\label{local:start}
For a crystalline $V$ of the indicated weights choose
an $\cO$-lattice $T$ stable under $G_K$. We have
matrices without parameter
\[
  C\in\Mat_n(\Ge),\qquad N\in\Mat_n(\AAE),\qquad
  \varphi(N)=NC,\qquad N\in\GL_n(\WE)
\]
satisfying \eqref{local:detC} and \eqref{local:modpi}. In every $G_j$,
\begin{equation}\label{local:exponents}
   \det C_j\in G_j^\times\prod_{\tau\mid j}\xi_\tau^{H_\tau}.
\end{equation}
The elementary divisors of $C$ in factor $\tau$ of
$\Bd\otimes E$ have exponents $\ttau$. The period
matrix $P$ of \eqref{local:Q} has arithmetic lattice of the prescribed
type and $P g(P)^{-1}=\rho_T(g)$ for each $g\in G_K$.
\end{prop}
\begin{proof}
Choose a uniformizer $\varpi_K$ with Eisenstein polynomial
$F(X)$ over $\Ks$. Write $k_K$ for the residue field of $K$ and map
$\BKring_K=W(k_K)[[X]]$ into $\Ain$ by
$X\mapsto x=[\varpi_K^\flat]$ using the weak topology.
The image lies in $\mathcal G_{\Qp}$, since
subtracting the constant leaves a multiple of $x$.
Also $F(x)$ is $\xi$ times a unit of
$\mathcal G_{\Qp}$. This follows from
Lemma~\ref{local:primitive} for $E=\Qp$, since
$\theta(F(x))=0$ and the reduction of $F(x)$ has
valuation one.

Use the covariant convention of \cite[\S2.1]{Bar}. The
cyclotomic character has Hodge--Tate weight $-1$. For example,
when $K=\Qp$ and $\varpi_K=p$, the rank-one module for
$\Zp(-1)$ has a basis with Frobenius multiplier $p-X$.
Indeed, for $g$ fixing the chosen roots of $p$, the ratio
$g(\bt)/\bt$ is a Frobenius-fixed unit of $W(\Cf)$, hence in
$\Zp^\times$. Taking normalized iterates shows that this ratio
is $g(t_*)/t_*=\chi_{\mathrm{cyc}}(g)$. Thus multiplying a
basis of $\Zp(-1)$ by $\bt$ gives an invariant basis over
$W(\Cf)$ for the Kummer tower, with multiplier $p-u$.
The $\Zp[[X]]$-span of this basis has height one, and hence is the
associated module by uniqueness \cite[Definition~2.1.4 and the
following paragraph]{Bar}. Here $p-X=-F(X)$, so the sign matters
for the Frobenius multiplier even though it leaves the height ideal
unchanged.

Set $h=m/n$. Kisin's finite-height theorem, in the form
\cite[Proposition~2.1.10]{Bar}, applies to the underlying
$\Zp$-lattice because its weights lie in $[0,h]$.
There is a finite free Breuil--Kisin module $M$ over $\BKring_K$ with
injective linearized Frobenius $\varphi^*M\to M$
and cokernel killed by $F(X)^h$. There is a
Frobenius-equivariant identification
\[
 M\otimes_{\BKring_K} W(\Cf)\simeq T\otimes_{\Zp} W(\Cf).
\]
We need just the forward implication of the crystalline action
criterion \cite[Theorem~2.1.12]{Bar}. It gives, for the action
of $g\in G_K$ transported to the left side,
\begin{equation}\label{local:g}
 (g-1)M\subset M\otimes_{\BKring_K}
     x\varphi^{-1}([\eps^\flat]-1)\Ain
       \subset x(M\otimes_{\BKring_K}\Ain),
\end{equation}
where $\eps^\flat$ denotes the compatible roots of unity defining
$t$. For $p>2$ this direction goes back to Gee, Liu and Savitt,
and the converse to Ozeki. Bartlett proves the stated criterion
also for $p=2$, with no intersection hypothesis on the Kummer
and cyclotomic towers.

The construction is functorial by \cite[\S2.1.2 and
Definition~2.1.4]{Bar}, so it respects $\cO$. The module is free of rank $n$ over
$\BKring_K\otimes_{\Zp}\cO$. This ring is a product of copies of
$\cO[[X]]$ since $E$ contains a normal closure of $K$. Modulo $X$ each factor of $M$ is
$\Zp$-free, hence torsion-free and free over $\cO$.
Lift a basis in each factor and use injectivity of $X$
and completeness to get freeness. The ranks are equal
by Frobenius after inverting $F(X)$ and the total rank
fixes them. Thus the linearized Frobenius matrix $C$
in such bases has entries mapping into $\Ge$, and its
determinant divides $(-\xi)^m$ there, by the height
bound applied in rank $n$.

Write $N\in\GL_n(\WE)$ for the displayed comparison
in the chosen bases. It satisfies $\varphi(N)=NC$.
Lemma~\ref{local:lift} gives integrality of $N$ and
\eqref{local:modpi} directly.

For $g\in G_K$ the matrix $A_g$ of the transported semilinear
action satisfies
\[
          \rho_T(g)g(N)=NA_g,\qquad A_g-I\in x\Mat_n(\AAE)
\]
by \eqref{local:g}. Here the bound on $A_g-I$ is obtained on
$M$ before applying the comparison matrix, so it requires no
integral inverse of $N$. The specialization $D=C|_{X=0}$ is defined
over $\Ks\otimes E$, so $g$ fixes $D$. Applying
$\rho_T(g)g$ to the $r$-th term in \eqref{local:Q} gives
\[
                  \varphi^r(N)\varphi^r(A_g)D_{[r]}^{-1}.
\]
Since $x$ is a Teichm\"uller element of positive valuation,
the estimate of Proposition~\ref{local:period} gives
$\rho_T(g)g(P)=P$ in the limit.

The columns of $P$ form a basis of $D_{\cris}(V)$
over $\Ks\otimes E$, since $P$ is invertible over
$\BB\otimes E$ and $\BB^{G_K}=\Ks$. In this basis
the strict filtered de Rham comparison identifies
\[
 \La(P)=\sum_{b\in\Z}\Fil^b D_{\mathrm{dR}}(V)
                               \otimes_{K} t^{-b}\Bd.
\]
Equivalently, a basis adapted to the filtration,
multiplied in the respective columns by $t^{-h_{\tau,i}}$
in factor $\tau$, gives a basis over $\Bd\otimes E$
after application of $P$. Indeed these columns are integral
by the definition of the filtration and their reductions form
a basis by Hodge--Tate comparison on the associated graded.
The adapted basis can be chosen over $K\otimes_{\Qp} E$.
Thus the lattice is arithmetic
and the elementary divisors of $P$ have exponents
$\ttau$. Proposition~\ref{local:period} gives the same
exponents for $C$. Its determinant divides $(-\xi)^m$,
a product of primes times a unit by Lemma~\ref{local:primitive}.
The orders just found give \eqref{local:exponents}.
\end{proof}

\section{Lattice chains and diagonal limits}\label{local:refine}

The matrix equation modulo $\pi$ describes lattices
$L_j\subset\Of^n$ satisfying $\varphi L_{j-1}\subset L_j$.
We will associate a diagonal endpoint to each coordinate
order on a single such configuration. The fact that two
orders give connected endpoints is the link between
potential diagonalizability and the classification.

\subsection{Factoring a modification}
Write $r_{\tau,k}=\#\{i:h_{\tau,i}\ge k\}$ for
$1\le k\le h_{\tau,n}$. A bar denotes reduction modulo the
coefficient uniformizer. Start with the matrix $C$ of
Proposition~\ref{local:start}.

\begin{lem}\label{local:factor}
In each factor $j$ there is a factorization
\begin{equation}\label{local:word}
       C_j=U_0 D_{s_1}(\xi_{\tau_1}) U_1
             \cdots D_{s_b}(\xi_{\tau_b}) U_b ,
           \qquad U_i\in\GL_n(G_j).
\end{equation}
There is one position for each pair $(\tau,k)$
with $\tau$ above $j$ and $1\le k\le h_{\tau,n}$.
Write $s_i=r_{\tau,k}$ for the size of that position. For fixed $\tau$ the
positions can be taken from right to left in increasing
order of $k$.
\end{lem}
\begin{proof}
Suppose that the current matrix is $A$ and we wish to
remove one layer of the exponents at $\tau$. The kernel of
$\theta_\tau(A)$ has rank $r$ equal to the number of positive
exponents, as one sees over the residue field $\Cp$ of $\Bd$.
It is a direct summand over $\cO_{\Cp}$, since the image is
finitely generated and torsion-free over a valuation ring, hence free.
Choose a basis beginning with a basis of the kernel. Lift its
matrix to $U\in\GL_n(G_j)$ by Lemma~\ref{local:good} and the
local unit test. By Lemma~\ref{local:primitive} we can write
\[
                 AU=A' D_r(\xi_\tau),\qquad A'\in\Mat_n(G_j).
\]
Over $\Bd$ at $\tau$ this enlarges the source lattice by adjoining
$t^{-1}$ times lifts of the kernel modulo $t$. The enlarged lattice
is independent of the lifts, so we may compute it in a Smith basis.
It subtracts one from every positive exponent, leaving the zeros
unchanged. At every other embedding $\xi_\tau$ is a unit.

Thus the $k$-th operation at $\tau$ has size $r_{\tau,k}$
and contributes a factor on the left of the previously removed
factors. When all exponents vanish we have removed precisely
$\sum_k r_{\tau,k}=H_\tau$ copies of $\xi_\tau$ from the
determinant for each $\tau$. The remaining matrix is invertible
by \eqref{local:exponents}. The inverses of the successive
basis changes supply the intervening factors in
\eqref{local:word}.
\end{proof}

After a totally ramified coefficient extension $E'/E$
of degree $d$ the factor $\xi_\tau$ becomes a unit
times the product of the $\xi_{\tau'}$ for $\tau'$
extending $\tau$. The proof is the same as for
Lemma~\ref{local:primitive}, with valuations $1/e$ and
$1/(ed)$. The image of $\Ge$ is in $\mathcal G_{E'}$.
Absorb the unit by an adjacent change of basis and
replace each position of size $r$ by $d$ consecutive
positions of size $r$, one per $\tau'$. We call
this the refinement. The relative order of these
$d$ positions is immaterial.

\paragraph{Bound for every lifted word.}
For a product, or word, of the form \eqref{local:word} with arbitrary
invertible intervening matrices, also over the restricted
series ring, every $i$-rowed minor in the de Rham
ring at any coefficient embedding $\tau'$ is divisible by
$t^{a_{\tau',i}}$. An $i$-rowed minor of a diagonal factor
of size $r$ must use at least $\max(0,i+r-n)$ of its modified
coordinates if it is nonzero. Thus Cauchy--Binet gives the exponent
\begin{equation}\label{local:bound}
       \sum_{k=1}^{h_{\tau',n}}\max(0,i+r_{\tau',k}-n)=a_{\tau',i} .
\end{equation}
Only the factors at $\tau'$ contribute. The equality counts
the entries at least $k$ among the $i$ smallest weights and
then sums over $k$.
The determinant automatically has the form
\eqref{local:exponents} and divides $(-\xi)^m$ in the integral ring. We shall require equality for the elementary divisors at the
junctions of paths.

\subsection{Lifting paths of lattice chains}\label{local:matching}
Fix the coefficient field with uniformizer $\pi$. A \emph{reduced
path} consists of the following data.
\begin{enumerate}
\item In each factor $j$, fix an ordered list of the positions
$(\tau,k)$ of \eqref{local:word}, with their prescribed sizes.
\item Choose $V_i(z)\in\GL_n(\Of[z])$ for $0\le i\le b$ in
each factor. Form the prefixes
\[
   F_0(z)=V_0(z),\qquad
   F_i(z)=F_{i-1}(z)D_{s_i}(y_{\tau_i})V_i(z)
            \quad(1\le i\le b).
\]
The reduced word in this factor has product $\Cbar_j(z)=F_b(z)$.
\item Choose a polynomial trivialization $\Nbar(z)$ satisfying
\eqref{local:modpi}. In particular $\det\Nbar_j(z)$ is a nonzero
constant. Frobenius acts on coefficients and fixes $z$.
\end{enumerate}

At $z=0,1$ these data give a chain in each factor. Suppressing
the parameter, put
\[
   L_{j,i}=\Nbar_j F_i\Of^n,\qquad L_j=L_{j,0}=\Nbar_j\Of^n.
\]
Thus
\[
   L_j\supseteq L_{j,1}\supseteq\cdots\supseteq L_{j,b}
       =\varphi L_{j-1}.
\]
A lattice is the $\Of$-span of a basis over $\Cf$, and $\varphi L$
is generated by the entrywise $p$-th powers of a basis of $L$.
At step $i$ we multiply $s_i$ vectors in a suitable basis by
$y_{\tau_i}$. Two endpoints \emph{agree} if the ordered positions
and all the lattices $L_{j,i}$ agree, including the intermediate
ones. The following lemma explains why one can disregard the
choice of bases in this definition.

\begin{lem}\label{local:match}
Suppose an integral word as in \eqref{local:word}, together
with a reduced trivialization $\Nbar$, gives the same
ordered positions and reduced lattice chains as the
endpoint of a reduced path. After an integral change of basis as in
Lemma~\ref{local:gauge}, that integral word can be
refactored without changing its product so that the
reduced invertible factors and the reduced trivialization
agree exactly with the prescribed ones.
\end{lem}
\begin{proof}
The two initial matrices $\Nbar_j$ differ on the right
by matrices in $\GL_n(\Of)$, since their columns span
the same lattice and are linearly independent. Lift
these changes to a single $B\in\GL_n(\Ge)$ by
Lemma~\ref{local:good}. Replace $C$ by
$B^{-1}C\varphi(B)$ and $\Nbar$ by $\Nbar\bar B$.
Only the outer invertible factors of the words change.
Now the total reduced product is fixed by the reduced
Frobenius equation and the endpoint trivialization.

In one factor put $D_i=D_{s_i}(\xi_{\tau_i})$.
Write $\bar U_i$ for the current invertible interleavings
and $V_i$ for the desired ones, with $0\le i\le b$.
Equality of the prefix lattices gives invertible
$H_i$ over $\Of$ so that the desired prefix ending
in $V_i$ is the current prefix ending in $\bar U_i$
multiplied on the right by $H_i$. In particular
$H_b=1$ and
\begin{equation}\label{local:compat}
           H_{i-1}\bar D_i=\bar D_i J_i,\qquad
           J_i=\bar U_i H_i V_i^{-1}\quad(1\le i\le b).
\end{equation}
Lift each pair $(H_{i-1},J_i)$ preserving the first
equality with $D_i$. Such a pair has the form
\[
  \left(
  \begin{pmatrix}A&y_{\tau_i} B'\\ C'&D'\end{pmatrix},
  \begin{pmatrix}A&B'\\ y_{\tau_i} C'&D'\end{pmatrix}
  \right).
\]
Lift the four blocks to $G_j$ and replace $y_{\tau_i}$
by $\xi_{\tau_i}$. Both matrices remain invertible
by the local test. Each $H_i$ with $i<b$ occurs in
exactly one pair to be lifted. Use hats for the lifts,
with $\widehat H_b=1$. The new interleavings
\[
          U_0\widehat H_0,\qquad
          \widehat J_i^{-1}U_i\widehat H_i
                    \quad(1\le i\le b)
\]
have the desired reductions and leave the product
unchanged by cancellation.
\end{proof}

\begin{lem}\label{local:generic}
At every internal junction there exists an integral
word with the prescribed reduction and exact Hodge type
$\ttau$ at every coefficient embedding $\tau$. It admits a
trivialization lifting the chosen $\Nbar$.
\end{lem}
\begin{proof}
Fix either set of reduced bases at the node. Lift the
invertible factors arbitrarily to $G_j$, then add
$\pi X_i$ to each with independent matrices $X_i$
over $\Zp$. Modulo $\pi$ there is no change.
For each embedding and each size $\ell$ consider the
minor on the last $\ell$ rows and columns. We will arrange
that this minor attains equality in \eqref{local:bound}. After
division by the predicted power of $t$, the reduction
of such a minor modulo $t$ is a polynomial in the
entries of the evaluated invertible factors. Indeed
apply Cauchy--Binet and retain just the terms of
minimal possible order. The polynomial is nonzero.
Indeed, with identity interleavings every factor of size
$r_{\tau,k}$ at the given embedding modifies an initial
segment, meeting the last $\ell$ coordinates in precisely
$\max(0,\ell+r_{\tau,k}-n)$ places. All other factors
are diagonal units at that embedding. Translation and
multiplication by the nonzero scalar $\tau(\pi)$
preserve nonvanishing as a polynomial. Finitely
many nonzero polynomials over $\Cp$ can be made
simultaneously nonzero with the variables in $\Zp$.
This gives the exact type in every factor. Use
Lemma~\ref{local:lift} for the trivialization.
\end{proof}

\begin{prop}\label{local:paths}
Suppose a finite sequence of reduced paths agrees at each
junction in the above sense. At the two outside endpoints
choose integral words lifting the chains, with exact elementary
divisors and arithmetic de Rham lattices for the associated
period matrices. Then the two outside representations connect
after base change.
\end{prop}
\begin{proof}
Choose one integral word at each internal node by
Lemma~\ref{local:generic}.
For each incident interval apply Lemma~\ref{local:match}
separately at each end. The reduced factorizations
now match exactly. Lift each polynomial invertible
factor over $\Of[z]$ coefficientwise to $G_j[z]$.
If its two values differ from the prescribed lifts,
correct them by linear interpolation of the differences.
This leaves the reduction unchanged. The resulting
matrix is invertible in $G_j(z)$ by the unit test and
Lemma~\ref{local:good}. Multiplying these factors with
the specified $D_i$ gives $C(z)$. Its reduction is the
prescribed one, so it admits a solution $N(z)$ lifting
the polynomial trivialization by Lemma~\ref{local:lift}.
The determinant and minor assertions follow from
\eqref{local:bound}. Trivializations at an endpoint agree
up to a left factor in $\GL_n(\cO)$.
Now apply Proposition~\ref{local:period}. The changes of basis
at the nodes give precisely the relations \eqref{local:nodes}
by Lemma~\ref{local:gauge}. Constant intervals at the ends can
be used to retain the prescribed outside matrices literally.
All hypotheses of Theorem~\ref{local:path} are satisfied.
\end{proof}

\subsection{The numerical data at a diagonal endpoint}\label{local:diagonal}
For a nondecreasing list $h$ let $P(h)$ be the convex
hull of its permutations in $\mathbf R^n$. Put
\[
  \hj=\frac{1}{e}\sum_{\tau\mid j}\ttau,\quad
  a_{j,d}=\sum_{i\le d}h^{(j)}_i,\quad
  H_j=a_{j,n},\quad P_j=P(\hj).
\]
Here $a_{j,d}$ is indexed by a residue embedding. The polytopes
$P_j$ are not to be confused with the period matrices $P$ of
\S\S\ref{local:criterion}--\ref{local:coef}.
These averages do not change under ramified enlargement
of coefficients and repeat under unramified enlargement.
If $x(I)=\sum_{i\in I}x_i$ then
\begin{equation}\label{local:poly}
 x\in P_j\quad\Longleftrightarrow\quad
 x(\{1,\ldots,n\})=H_j,\quad x(I)\ge a_{j,|I|}
 \text{ for every }I.
\end{equation}
Indeed, by taking complements the inequalities are
equivalent to upper bounds by sums of the largest
entries. After ordering coefficients, any real linear
functional is a constant times the total sum plus a
nonnegative linear combination of sums over the subsets
with largest coefficients. The same permutation maximizes
all these sums. Separation proves the assertion.

Fix the ordered positions of a word at $j$. For a diagonal
chain, record a step of size $r$ by a column of $n$ zeros and
ones with $r$ ones, indicating the modified coordinates.
Each one adds $1/e$ to the corresponding valuation.
Call a table of such columns \emph{labelled} if at every
embedding $\tau$ there is a single permutation $\sigma_\tau$
such that its column at $(\tau,k)$ is
\[
                \left(1_{\{h_{\tau,\sigma_\tau(i)}\ge k\}}\right)_i
                \quad\text{for all } k.
\]
Only a labelled table will be needed at an outside endpoint.

\begin{lem}\label{local:balanced}
If a binary table has the prescribed column sums and row
sums $e x_i$, then $x\in P_j$. Conversely, given rational
$x\in P_j$, after sufficiently divisible totally ramified
enlargement of coefficients there is a labelled table with
row sums $e' x_i$, for $e'$ the new ramification index.
\end{lem}
\begin{proof}
For any set $I$ of rows,
\[
       x(I)\le\frac1e\sum_{\tau\mid j}
                \sum_{k=1}^{h_{\tau,n}}\min(|I|,r_{\tau,k})
             =\sum_{\ell=n-|I|+1}^n h^{(j)}_\ell ,
\]
with equality on the full set. Use \eqref{local:poly}.
Conversely express $x$ as a rational convex combination
of permutations of $\hj$. The coefficients may be taken
rational by solving on a minimal affinely independent set.
Make $e'/e$ divisible by their denominators. Each $\tau$
has $e'/e$ extensions. Distribute these extensions among
the permutations in the chosen proportions, using the same
proportions above every $\tau$. The permuted lists now have
average $x$, as required.
\end{proof}

A diagonal endpoint is specified by diagonal matrices $C,N$
as in Proposition~\ref{local:period}, without parameter, with
each $C_j$ a product of the diagonal steps of a labelled
table and diagonal units. Each step multiplies the indicated
coordinates by $\xi_\tau$ up to units. Such matrices are
words of the form \eqref{local:word} by inserting permutations.
The period matrix is diagonal and its lattice is arithmetic,
since in each embedding it has the required exponents up to a
permutation. These permutations assemble over $\OL\otimes E$
using the idempotents of that algebra.

Write $\ell_{ji}$ for the valuations of the diagonal of
$\Nbar_j$ and $s_{ji}$ for those of $\Cbar_j$.
The row sums of the table are $e s_{ji}$. Thus
Lemma~\ref{local:balanced} and \eqref{local:modpi} give
\begin{equation}\label{local:polydata}
              s_j=p\ell_{j-1}-\ell_j\in P_j\qquad (j\bmod f).
\end{equation}
We call a rational point $s=(s_j)$ of this product an array.
It determines the $\ell_j$ uniquely by
\begin{equation}\label{local:average}
        (p^f-1)\ell_j=\sum_{b=1}^{f}p^{f-b}s_{j+b}.
\end{equation}
In particular all their entries are nonnegative.

\subsection{Exchanging two steps}\label{local:switches}
Two diagonal chains with the same outer lattices and column
sizes need not give the same intermediate lattices. The
following two lemmas account for that freedom.

\begin{lem}\label{local:switch}
Binary tables with the same row sums and column sums
are related by switches
$\left(\begin{smallmatrix}1&0\\0&1\end{smallmatrix}\right)
\leftrightarrow
\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$.
One may require that the two chosen rows agree in
every column strictly between the two selected columns.
\end{lem}
\begin{proof}
In the bipartite graph of rows and columns, orient the
edges of disagreement from row to column for an excess
one and from column to row for a missing one.
Every vertex is balanced. Decompose the edges into
simple directed cycles. The entries of each cycle
alternate between ones and zeros, and it suffices to
reverse such an alternating cycle. A four-cycle is a
switch. In a longer cycle choose a chord from a row
vertex to a nonadjacent column vertex. The chord
and the two paths give two shorter cycles. Exactly
one is alternating for the present entry on the chord.
Reverse it by induction. The other is now alternating.
Reverse it too, restoring the chord and reversing
exactly the chosen cycle. Finally, for the two rows in
a switch, read the columns where they differ as a word
in two symbols. Any exchange can be obtained by
successive adjacent interchanges of unlike symbols,
which proves the additional condition.
\end{proof}

\begin{lem}\label{local:rotate}
A switch with this additional condition is realized
by a polynomial family of reduced words. The matrices
$\Nbar_j$ and the total products $\Cbar_j$ stay fixed.
\end{lem}
\begin{proof}
Choose $w$ of valuation
$1/e'$ for the current ramification index $e'$ and use
diagonal bases with transitions written with $w$. Any remaining
diagonal unit factor is put at the end of the word. In the two coordinates
and in the basis just before the first selected step,
use the path
\[
 W(z)=
 \begin{pmatrix}1&z\\0&1\end{pmatrix}
 \begin{pmatrix}1&0\\-z&1\end{pmatrix}
 \begin{pmatrix}1&z\\0&1\end{pmatrix}.
\]
It joins the identity to a signed interchange.
Insert $W(z)$ on the left of the first diagonal
transition and $W(z)^{-1}$ on the right of the second.
Every intervening transition and the product throughout
this segment are scalar on the two coordinates.
Thus the total transition stays fixed. At $z=1$
the intermediate lattice chain has exactly the desired
switch. All factors have the required polynomial
description after replacing $w$ by the respective
$y_{\tau'}$ up to units.
\end{proof}

\begin{prop}\label{local:label}
Every rational array is realized by a diagonal endpoint after
finite enlargement of coefficients. Its Newton slopes are the
entries of $\frac1f\sum_j s_j$. In particular
\begin{equation}\label{local:commoncuts}
     \ct=\{\,|I|:\varnothing\ne I\subsetneq\{1,\ldots,n\},
                        \ s_j(I)=a_{j,|I|}\text{ for every }j\,\}.
\end{equation}
Any two diagonal endpoints with the same array connect after
base change.
\end{prop}
\begin{proof}
Apply Lemma~\ref{local:balanced} to each $s_j$. Take the
ramification index $e'$ sufficiently divisible that also
$e'\ell_{ji}$ are integers. Choose $w$ of valuation $1/e'$ and
put $\Nbar_j=\diag(w^{e'\ell_{ji}})_i$. In each selected
coordinate at a step for $\tau'$ use $\xi_{\tau'}$ times a
unit lifting $w/y_{\tau'}$, and use one elsewhere. The
resulting $C$ has reduction with diagonal entries
$w^{e's_{ji}}$, so \eqref{local:modpi} holds. Lift the
trivialization separately on each coordinate by
Lemma~\ref{local:lift}.

For any diagonal endpoint the specialization $D=\redp(C)$
has entries of valuations $s_{ji}$ on the diagonal in factor
$j$, since each $\xi_\tau$ specializes to $-\pi$ and units
specialize to units. Taking $L$ large enough, the product
giving $\Phi^{f_L}$ runs around the cycle of $j$'s equally
often. This proves the slope formula. The average of the
$a_{j,d}$ is $H(d)$, since $\tau^{-1}|_K$ runs through all
embeddings of $K$ equally often. The least sum of $d$ entries
of the average of the $s_j$ equals this lower bound exactly
when one set of $d$ coordinates attains the bound at every
$j$. This proves \eqref{local:commoncuts}.

For equal arrays, refine over a common coefficient field.
The diagonal lattices $L_j$ agree by \eqref{local:average},
since only valuations matter. Reorder the positions identically
on both sides, using commutativity of the diagonal factors and
retaining their units. Now the two tables have equal margins.
Use Lemmas~\ref{local:switch} and \ref{local:rotate}, then
Proposition~\ref{local:paths}. If the tables already agree,
one constant reduced path suffices.
\end{proof}

\subsection{Two coordinate orders on one configuration}\label{local:limit}

Call a tuple $L_j\subset\Of^n$ of lattices \emph{admissible}
if $\varphi L_{j-1}\subset L_j$ and the valuations of the
elementary divisors of each inclusion belong to $P_j$.
Elementary divisors exist by elimination over a valuation ring.
Choose a total order on the coordinates and use the same order
for every $j$.
Use upper triangular basis matrices, obtained by elimination
on successive last rows. The diagonal valuations are intrinsic,
since any two such bases differ on the right by an invertible
upper triangular matrix over $\Of$.
Write $\ell_{ji}$ for these valuations on $L_j$, keeping the
original coordinate names.

\begin{prop}\label{local:tuple}
For an admissible tuple every coordinate order gives an
array $s$ by \eqref{local:polydata}. The corresponding
diagonal endpoints for any two orders connect after base
change. The tuple attached to the crystalline point of
Proposition~\ref{local:start} is admissible, and the original
representation connects to each of its diagonal endpoints.
\end{prop}

\paragraph{The array and the choice of chain.}
The numerical assertion follows directly from principal minors.
Indeed, for triangular bases $B_j$ of $L_j$ the transition
\[
           M_j=B_j^{-1}\varphi(B_{j-1})
\]
is integral and upper triangular, with diagonal valuations
$s_{ji}=p\ell_{j-1,i}-\ell_{ji}$. For any set $I$ of size $d$,
$s_j(I)$ is the valuation of the principal minor on $I$.
The least valuation of all $d$-rowed minors is the sum of the
$d$ smallest Smith valuations. Indeed, the ideal generated by
these minors is unchanged by invertible row and column operations,
so it can be read off in Smith form. Admissibility bounds this sum
below by $a_{j,d}$, with equality for $d=n$. Hence $s_j\in P_j$
by \eqref{local:poly}. In particular the array is determined
before choosing any intermediate lattices.

For a crystalline point we retain the chains of
Lemma~\ref{local:factor}. Indeed, by Cauchy--Binet every
$d$-rowed minor of the reduced product has valuation at least
\[
           \frac1e\sum_{\tau\mid j}\sum_k
                       \max(0,d+r_{\tau,k}-n)=a_{j,d},
\]
with equality for the determinant. The same description of
the least minor valuations proves admissibility.

For a general admissible tuple choose Smith bases for the
inclusions $\varphi L_{j-1}\subset L_j$. By
Lemma~\ref{local:balanced}, after refinement the Smith
valuations are the row sums of a labelled table divided
by the new ramification index. Its columns prescribe the
successive modifications in these bases. The last lattice
is the desired one because ideals in $\Of$ are determined
by their valuations when principal. Changes to the initial
and final bases are absorbed in the outer invertible factors.
In particular we can start at $B_j$ and finish at
$\varphi(B_{j-1})$. We shall use the same intermediate
lattices for both coordinate orders.

\begin{lem}\label{local:DVR}
After refinement to sufficiently divisible coefficient
ramification index $e'$, each triangular diagonal valuation
lies in $(1/e')\Z$. From one step to the next it increases
by zero or $1/e'$.
\end{lem}
\begin{proof}
Fix an original step $B D_r(y)$ in an adapted basis $B$.
For rational $0\le u\le1/e$ take the intermediate lattice
$B D_r(y_u)\Of^n$ with $v(y_u)=u$. It depends only on
$u$. The sum of the last $d$ diagonal valuations equals
the minimum valuation of the nonzero minors on the last
$d$ rows, as is seen in a triangular basis. It is the
minimum of finitely many functions $b+ku$ with $b$ rational
and $k$ integral, by counting modified columns. Each
diagonal valuation is therefore piecewise affine with
integer slopes and rational breakpoints.

For $u<u'$ the later lattice is contained in the earlier
one and contains its multiple by $y_{u'}/y_u$. Comparing
diagonals of the triangular transition and its inverse
bounds every increment between zero and $u'-u$.
All slopes are consequently zero or one. Choose $e_1$
divisible by $e$ clearing the denominators of the initial
valuations and all breakpoints in all steps. For every
multiple $e'$ of $e_1$, refinement amounts precisely to
sampling these lattices at intervals of $1/e'$, proving
the assertion.
\end{proof}

Fix $w\in\Of$ of valuation $1/e'$ and normalize the triangular
diagonals to powers of $w$ by multiplying columns by units.
Use $B_j$ for the matrix of $L_j$ and $\varphi(B_{j-1})$
for that of its last sublattice. Let $\ell_{ji}$ denote
the valuation of the $i$-th diagonal entry of $B_j$.

\begin{lem}\label{local:torus}
There is a polynomial family of reduced words and
trivializations from the refined chains to
diagonal chains, allowing changes of bases at the
endpoints. At the diagonal end the exponents of $w$
added by each step in each coordinate are $0$ or $1$.
\end{lem}
\begin{proof}
For each triangular basis matrix $B$ use
\[
   B(z)=T(z)B T(z)^{-1},\qquad
   T(z)=\diag(z^{n-1},z^{n-2},\ldots,1).
\]
Every such expression is polynomial. Since the Frobenius
in characteristic $p$ acts on the coefficients and
fixes $z$, the final bases remain
$\varphi(B_{j-1}(z))$. For each consecutive transition
$M$ in the chain, both $M$ and $w M^{-1}$ are integral
upper triangular. After conjugation they are still
integral over $\Of[z]$. The diagonal entries of $M$
are powers of $w$ with exponents in $\{0,1\}$, of sum
equal to the size $r$ of the step.

Write $M(z)$ for the conjugated transition. To factor it over
$\Of[z]$, move the indices with diagonal entry $1$ to the
front, preserving their order, by applying the same permutation
to rows and columns. The
corresponding principal block $A$ is upper unitriangular,
so $A^{-1}$ is polynomial over $\Of$. Block elimination gives
\[
 \begin{pmatrix}A&B'\\ C'&D'\end{pmatrix}
 \ \sim\ \diag(I_{n-r},J),\qquad J=D'-C'A^{-1}B'.
\]
Here the changes on both sides are invertible over $\Of[z]$.
The lower right block of the permuted $wM(z)^{-1}$ is
$wJ^{-1}$, so all its entries belong to $\Of[z]$. Since $\det A=1$
and $\det M(z)=w^r$, we have $\det J=w^r$ and
$\det(wJ^{-1})=1$. It follows that $J$ is $w$ times an
invertible polynomial matrix. This yields invertible factors
around $D_r(w)$, including when one block is empty.
Over $\Of[z]$ absorb the
constant unit change from $w$ to $y_{\tau'}$ at
the position in question. Thus we get precisely a
reduced word of the prescribed form. Set
$\Nbar_j(z)=B_j(z)$. Its determinant is a nonzero
constant. Multiplication of the transitions gives
$\Cbar_j(z)=B_j(z)^{-1}\varphi(B_{j-1}(z))$, so
the reduced equation holds. The original lattices
are obtained at $z=1$ and the diagonal lattices
at $z=0$. Replacing $z$ by $1-z$ reverses orientation
when necessary.
\end{proof}

\begin{proof}[Completion of the proof of Proposition~\ref{local:tuple}]
Choose a single refinement for the two orders. By
Lemma~\ref{local:DVR} and the numerical assertion above we may
take $e'$ sufficiently divisible that both orders satisfy the
conclusion of that lemma and both arrays admit labelled tables
by Lemma~\ref{local:balanced}.

For either order the diagonal limit in Lemma~\ref{local:torus}
gives a binary table with the prescribed column sums. Its
row sums telescope to
\[
                       e'(p\ell_{j-1,i}-\ell_{ji})=e's_{ji}.
\]
Thus this table and the chosen labelled table have the same
margins. Their initial lattices also agree, by
\eqref{local:average}. Lemmas~\ref{local:switch} and
\ref{local:rotate} join the diagonal limit to the labelled
chain. At that end we may therefore use the diagonal lift
of Proposition~\ref{local:label}.

Both paths start at the same chain, including its intermediate
lattices. Reverse the first path and follow the second.
Proposition~\ref{local:paths} connects the two diagonal lifts,
and Proposition~\ref{local:label} allows any endpoints with
the same arrays. For a crystalline point, take just one path,
using the original integral word at its starting point.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{local:pd}]
After restriction and twist, use Proposition~\ref{local:start}
and Proposition~\ref{local:tuple} with any coordinate order.
The diagonal endpoint gives a sum of crystalline characters.
Undo the twist using \S\ref{local:rules}.
\end{proof}

\section{The case of no contacts}\label{local:contacts}

By \S\ref{local:oncomp} it suffices to compare representations
whose polygons meet only at $0,n$. Apply the construction of
Theorem~\ref{local:pd} to each representation, and take a common
coefficient field. By Proposition~\ref{local:invariant} neither
diagonal endpoint has a contact. By \eqref{local:commoncuts}
we now have a problem about rational points of a product of
polytopes. We show that both arrays can be brought to the same
point, the tuple of their barycentres.

\subsection{Moving two coordinates along the cycle}

Call an index $j$ active if $P_j$ is not a point. If there are
none, the array is already the tuple of barycentres. If there
is just one, repeat the cycle twice by unramified enlargement
of the coefficient field. We may thus suppose from the outset
that there are at least two active indices and $f\ge2$.
Let $\ed_i$ denote the $i$-th standard basis vector. Fix two
coordinates $i,k$ and set $v=\ed_i-\ed_k$. Choose a
segment from $r$ to $r+d$ in cyclic order, with
$1\le d<f$, such that
\begin{equation}\label{local:skip}
           s_{qi}=s_{qk}\qquad(r<q<r+d).
\end{equation}
We use integer representatives along this segment.
For $\delta\in\Q$ change the vectors of lattice valuations
in \eqref{local:polydata} along this segment by setting
\[
         \ell'_{r+b}=\ell_{r+b}+p^b\delta v
                            \qquad(0\le b<d).
\]
Leave the other $\ell_q$ unchanged. In the transition data the
intermediate changes cancel.
Only the two ends change, by
\begin{equation}\label{local:move}
             s'_r=s_r-\delta v,\qquad
             s'_{r+d}=s_{r+d}+p^d\delta v .
\end{equation}
We call this an elementary change if both new vectors
are in their respective polytopes. The case $d=1$
changes just one lattice with no intervening condition.
Longer segments let us pass across a run of places
where the two coordinates are forced to be equal.

For example, take $n=2$, $f=4$, and weight lists
$(1,3),(2,2),(1,3),(2,2)$ in cyclic order. Start with
\[
          s_0=(1,3),\quad s_1=(2,2),\quad
          s_2=(3,1),\quad s_3=(2,2).
\]
Here no single lattice can change, since each is
adjacent to a transition whose polytope is a point.
Taking $r=0$, $d=2$, $v=\ed_2-\ed_1$ changes the two
nonconstant transitions to $(1+\delta,3-\delta)$
and $(3-p^2\delta,1+p^2\delta)$. For $0<\delta<2/p^2$
both lie in the relative interiors of their respective segments.

\begin{prop}\label{local:elementary}
An elementary change connects the two diagonal
endpoints after finite base extension.
\end{prop}
\begin{proof}
The assertion for $\delta=0$ follows from
Proposition~\ref{local:label}. Interchanging the coordinates
if necessary, take $\delta>0$. Use $w^u$ for compatible powers of
valuation $u$, obtained from integral powers of a
single parameter of sufficiently small positive
rational valuation. These powers are multiplicative in the exponent
and $\varphi(w^u)=w^{pu}$.

Set $B_q=\diag(w^{\ell_{qa}})_a$ for all $q$. We
exhibit one configuration of lattices with two diagonal
limits. On the segment replace these basis matrices by
\begin{equation}\label{local:special}
 B^*_{r+b}= B_{r+b}\big(I+w^{-p^b\delta}E_{ki}\big)
                                \qquad(0\le b<d)
\end{equation}
and put $B^*_q=B_q$ elsewhere. The new off-diagonal
entry at $q=r+b$ has valuation $\ell_{qk}-p^b\delta
=\ell'_{qk}$, nonnegative by \eqref{local:average}.

In the transition $(B^*_q)^{-1}\varphi(B^*_{q-1})$
the diagonal entries are $w^{s_{qa}}$. At each
interior index the two elementary matrices cancel
because of \eqref{local:skip} and the factor $p$ in
successive exponents. Thus the only additional entries
are in position $(k,i)$ and are
\[
           -w^{s_{ri}-\delta}\quad\text{at }r,\qquad
            w^{s_{r+d,k}-p^d\delta}\quad\text{at }r+d .
\]
Every $u$-rowed minor of the transition has valuation
at least $a_{q,u}$ at index $q$. For diagonal terms
this is \eqref{local:poly}. A term using the additional
entry can use only diagonal entries outside
$\{i,k\}$. Its valuation is therefore the sum of
$u$ entries of $s'_r$ including $i$ and excluding
$k$, or of $s'_{r+d}$ including $k$ and excluding
$i$, respectively. Both sums have the required bound.
The determinant valuation is $H_q$. In particular the
transitions are integral and their Smith valuations
belong to $P_q$.

We have proved admissibility of the tuple with bases $B^*_q$.
Use Proposition~\ref{local:tuple} in two coordinate orders,
with $i,k$ adjacent. Taking $k$ first makes
\eqref{local:special} upper triangular, with the original
diagonal valuations. Taking $i$ first, the projection in
this two-dimensional summand to coordinate $k$ is the ideal
of valuation $\ell_{qk}-p^b\delta=\ell'_{qk}$ on the segment.
The determinant valuation is unchanged, so the other
triangular valuation is $\ell'_{qi}$. This gives the two
arrays in \eqref{local:move}.
\end{proof}

\subsection{Reaching the barycentre}

For $x\in P(h)$ call a nonempty proper subset $I$ \emph{tight}
if $x(I)$ is the sum of the $|I|$ smallest entries of $h$.
A transfer from $k$ to $i$ means adding a small positive
multiple of $\ed_i-\ed_k$. It is possible exactly when no
tight set contains $k$ and omits $i$, by \eqref{local:poly}.
In particular, when $x_i<x_k$ this transfer is possible,
as one sees by moving towards the point with these two
coordinates interchanged. Thus if neither transfer is possible,
the two entries are equal.

We separate the argument into two parts. At the boundary, we
will choose changes that strictly decrease the total number of
tight sets. In the relative interior we can solve for the
required changes directly from \eqref{local:average}.

\begin{lem}\label{local:interior}
Suppose no proper nonempty set is tight at every index of the
array. By finitely many elementary changes one can move
each $s_j$ into the relative interior of $P_j$.
\end{lem}
\begin{proof}
Count the pairs $(j,I)$ with $I$ tight at $j$. Suppose
$s_{j_0}$ is on the relative boundary of $P_{j_0}$. We first
choose a tight set $I$ there such that
\[
             s_{j_0 i}<s_{j_0 k}\qquad(i\in I,\ k\notin I).
\]
Indeed, sort $x=s_{j_0}$ temporarily and put $h=\mathbf h^{(j_0)}$.
By \eqref{local:poly} there is a tight initial segment of some
size $0<u<n$. Comparing the equality at $u$ with the
inequalities at $u-1$ and $u+1$ gives
\[
                    x_u\le h_u\le h_{u+1}\le x_{u+1}.
\]
If $x_u=x_{u+1}$, both neighbouring cuts are tight as well.
Repeat along this run of equal entries. At least one end gives
a strict internal cut, since a constant $x$ would be the
barycentre and hence in the relative interior.

By hypothesis $I$ is slack at some $j_1$. Express $s_{j_1}$
as a convex combination of permutations of $\mathbf h^{(j_1)}$.
In some term of positive coefficient an entry $i\in I$ is
strictly larger than an entry $k\notin I$, since otherwise
$I$ would be tight. Interchanging these entries in a small
fraction of that term permits a transfer from $i$ to $k$ at
$j_1$. At $j_0$ tightness forbids this transfer, while the
strict cut permits the opposite one.

Starting at $j_0$, let $j_2$ be the first index permitting
$i\to k$. In integer representatives,
$j_0<j_2\le j_0+f-1$. Let $r$ be the last index of $[j_0,j_2)$
permitting $k\to i$. The interval contains at least one such
index, namely $j_0$. Then
$d=j_2-r$ satisfies $1\le d<f$. At each intervening index
neither transfer is possible, so \eqref{local:skip} holds.
With $v=\ed_i-\ed_k$ take $\delta=-\varepsilon$ in
\eqref{local:move}. This transfers $\varepsilon$ from $k$
to $i$ at $r$ and $p^d\varepsilon$ from $i$ to $k$ at $j_2$.

Choose $\varepsilon>0$ rational and so small that every
previously strict inequality remains strict. Since $i\to k$ was forbidden
at $r$, some tight set there contained $i$ and omitted $k$. The change makes that set slack.
Thus the count decreases strictly, and no common tight set
can appear. Repetition terminates with all factors in their
relative interiors.
\end{proof}

\begin{lem}\label{local:connect}
Every rational array with no common tight set can be joined
by elementary changes to
\[
                s_j^{\,0}=(H_j/n,\ldots,H_j/n)
                           \qquad\text{for all }j,
\]
after repeating the cycle if necessary.
\end{lem}
\begin{proof}
Apply Lemma~\ref{local:interior}, retaining the notation
$s$ for the resulting array. Write $\Delta s_j=s_j^{\,0}-s_j$ and let $\Delta\ell_j$ be the corresponding
difference of the vectors in \eqref{local:average}. Since
$\Delta s_j$ has coordinate sum zero, so does $\Delta\ell_j$.

For each active $r$ let $r+d$ be the next active index in
cyclic order. Then $1\le d<f$. Every intermediate polytope
is a point, so \eqref{local:skip} holds for every pair of
coordinates and $\Delta s_{r+b}=0$ for $0<b<d$. Thus
\[
            \Delta\ell_{r+b}=p^b\Delta\ell_r
                         \qquad(0\le b<d).
\]
Decompose
\[
            \Delta\ell_r=\sum_{i=1}^{n-1}
                           \Delta\ell_{ri}(\ed_i-\ed_n).
\]
Each summand prescribes exactly the displacement on this
segment underlying \eqref{local:move}. The half-open segments
$[r,r+d)$ partition the cycle, so the sum of all the
prescribed displacements gives $\Delta\ell$, and hence
$\Delta s$. It remains to keep each intermediate array in
its polytopes.

The segment from $s$ to $s^0$ is contained in the relative
interior. At an active index every nonempty proper subset inequality
is strict there, since permuting two unequal weights across
that subset changes its sum. By compactness the finitely
many inequalities have a uniform positive margin along the
segment. Fix an order on the list of displacements, divide
each by $M$, and repeat the list $M$ times. Each full list
advances by $\Delta s/M$. Within one list the deviation
from its starting point is bounded by the largest norm of
an unscaled partial sum divided by $M$. For $M$ large, all
inequalities therefore hold throughout. No inactive index
changes, so the intervening equalities \eqref{local:skip}
remain valid at every step.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{local:main}]
Necessity is Proposition~\ref{local:invariant}. For sufficiency
use the induction at the end of \S\ref{local:subsectioncontact}
and the diagonal reductions at the start of this section.
Lemma~\ref{local:connect} joins both arrays to the same array.
Propositions~\ref{local:elementary} and \ref{local:label} realize
the changes by affinoid families. There are finitely many
rational subdivisions, changes of basis and field extensions.
Take a common extension and undo the twist as in
\S\ref{local:rules}. This proves the result, including rank
one where each polytope is a point.
\end{proof}

\section{Induced representatives and fixed determinant}\label{local:consequences}

\begin{proof}[Proof of Corollary~\ref{local:canonical}]
Consider a block of length $b$ between consecutive contacts
or endpoints $a,a+b$. For each label $\sigma$ choose one
extension to $K_b$ and order the $b$ extensions cyclically by
a Frobenius generator of $\Gal(K_b/K)$. Assign to them, in
order, the weights
\[
                  h_{\sigma,a+1},\ldots,h_{\sigma,a+b}.
\]
There is a crystalline character $\chi$ with this list. Indeed
the rank-one construction of \S\ref{local:realize} takes a
Frobenius eigenvalue of the required valuation and the indicated
filtration. The induction of $\chi$ is crystalline. By Shapiro's
lemma in degree zero and the tensor identity, its crystalline
module is that of $\chi$ with the unramified scalar field
restricted from $(K_b)_0$ to $K_0$.
This has rank $b$. The same identity for the filtered de Rham
module gives the prescribed block of weights. After restriction
to $K_b$ the induction is the sum of the conjugate characters.
Each has slope $(H(a+b)-H(a))/b$.

If $b>1$, some label has a nonconstant list on the block by
Corollary~\ref{local:count}. A nonconstant nondecreasing list
has no nontrivial cyclic period, since the cyclic list has
only one strict drop. Thus all conjugate characters are
distinct. Over an algebraic closure, a subrepresentation
restricts to a sum of some of these distinct character lines.
The quotient $\Gal(K_b/K)$ permutes them transitively, so the
induction is absolutely irreducible. Taking the sum over the blocks gives the polygon of chords, hence
the required class by Theorem~\ref{local:main}.
\end{proof}

\begin{rem}
The degree of the unramified extension used for a single
block can be optimal. Take $K=\Qp$, $n>1$ and weights
$(0,\ldots,0,1)$. In the class with no contacts, each slope
is positive. If a sum of crystalline characters over $L$
represents this class, each slope belongs to
$[L:\Qp]^{-1}\Z$ by weak admissibility in rank one. Their
sum is one, so $[L:\Qp]\ge n$. The induction in
Corollary~\ref{local:canonical} splits into characters over
the unramified extension of degree $n$. This concerns the
field of definition of a diagonal representative. The
connection itself may require further restriction.
\end{rem}

\begin{proof}[Proof of Theorem~\ref{local:detfix}]
Forgetting the determinant gives the necessity of the contact
condition. To prove sufficiency we give a construction on the
entire unrestricted crystalline lifting ring. The key observation
is that restriction to an unramified extension of degree $d$
raises the Frobenius value of an unramified character to its
$d$-th power. Taking $d=n$ would therefore supply an $n$-th
root of the determinant discrepancy. In fact only the $p$-part
of $n$ is needed, since the discrepancy is residually trivial.

Choose $L$ so that the given representation $V$ and the desired
endpoint $W$ lie on a common geometric component with trivial
reduction, using Theorem~\ref{local:pd} or \ref{local:main}.
In the first case $W$ is diagonal. In the second we take $L$
large enough that the two determinants agree. Write
$\psi=\det V$ over $G_L$ and take coefficients large enough
for both points and for the labels over the unramified extension
$M/L$ of degree $p^a$, where $n=p^a n'$ and $p\nmid n'$.

Let $A$ be the reduced $p$-torsion-free framed crystalline lifting
ring over $L$ with these weights and trivial reduction. For its
universal representation $\rho_A$ form the character
\[
                   \eta=\psi\,(\det\rho_A)^{-1}.
\]
It is residually trivial. At each finite-extension point $\eta$
is crystalline of weight zero at every label, hence unramified.
Indeed its filtered Frobenius module is determined by the unit
eigenvalue of $\varphi^{f_L}$ and is realized by an unramified
character. Since $A[1/p]$ is reduced and Jacobson with finite
residue extensions, $\eta(g)-1$ vanishes there for each $g\in I_L$.
It vanishes in $A$ by $p$-torsion-freeness.

The group $1+\mathfrak m_A$ is pro-$p$, as is seen by reducing
modulo successive powers of $\mathfrak m_A$. Thus $\eta$ factors
through the unramified pro-$p$ quotient $q_L:G_L\to\Zp$.
Normalize $q_L$ and $q_M$ by sending arithmetic Frobenius to $1$.
Write $\eta=\lambda\circ q_L$ and put
\[
           \chi(g)=\lambda\bigl(q_M(g)/n'\bigr),\qquad g\in G_M .
\]
This makes sense since $n'$ is a unit in $\Zp$. Now
$q_L|_{G_M}=p^a q_M$, so
\[
        \chi^n=\eta|_{G_M},\qquad
        \det\bigl(\rho_A|_{G_M}\otimes\chi\bigr)=\psi|_{G_M}.
\]
The twisted lift still has trivial reduction. Its specializations
are crystalline with the pulled-back weights, since $\chi$ is
unramified. By universality and density of finite-extension
points as above, this gives a morphism from $\operatorname{Spec}A[1/p]$
to the fixed-determinant crystalline generic fibre over $M$.

After extending scalars to $\OL$, the image of the common
component is irreducible, hence lies in one component of the
target. Wherever the determinant was already $\psi$, the
character $\lambda$ specializes to $1$, so the construction
agrees with restriction at that point. In particular it fixes
both prescribed endpoints after restriction in
Theorem~\ref{local:main}. In Theorem~\ref{local:pd} it fixes the
restriction of $V$ and takes the diagonal endpoint to another
sum of crystalline characters, now of determinant $\psi|_{G_M}$.
\end{proof}

\Needspace{12\baselineskip}
\section*{AI disclosure}
During the preparation of this article, the authors used ChatGPT
(OpenAI) as an assistant in mathematical research and manuscript
preparation. Its use included exploring proof strategies, checking
mathematical arguments, investigating possible simplifications,
assisting with computations and verification scripts, checking
references, and drafting and revising portions of the exposition.

\end{document}